\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Trefoil markings and cyclic support for two Andrews--Curtis pairs},
  pdfauthor={Fereydoun Memarzanjany},
  pdfsubject={Group Theory (math.GR), Geometric Topology (math.GT). MSC 2020: 20F05, 20E05, 20E06, 57M05, 57M07},
  pdfkeywords={Andrews--Curtis conjecture, balanced presentations, trefoil knot group, generating pairs, Stallings foldings, cyclic coset support}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\Inn}{\mathrm{Inn}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\AK}{\mathrm{AK}}
\newcommand{\AC}{\mathrel{\sim_{\mathrm{AC}}}}
\newcommand{\ncl}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\cc}[2]{{}^{#1}\!#2}
\newcommand{\w}[1]{\mathtt{#1}}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rot}{rot}
\DeclareMathOperator{\cy}{cyc}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Wh}{Wh}

\begin{document}
\raggedbottom
\title[Trefoil markings and cyclic support]{Trefoil markings and cyclic support for two Andrews--Curtis pairs}
\author{Fereydoun Memarzanjany}
\subjclass[2020]{Primary 20F05; Secondary 20E05, 20E06, 57M05, 57M07}
\keywords{Andrews--Curtis conjecture, balanced presentations, trefoil knot group, generating pairs, Stallings foldings, cyclic coset support}
\date{2 January 2027}

\begin{abstract}
In a coprime torus group we classify the generating pairs on which a primitive word represents a given height-one element up to conjugacy. For either trefoil quotient of $P_1=(\mathtt{bABAbaa},\mathtt{BBabAba})$, the reduced carrying pairs $(x^i,y^j)$ have indices $(4+21k,3+16k)$ or $(17+21k,13+16k)$ for $k\ge0$. None supports one defining relation. Put $R=x^3y^2$ and $S=(x^iy^j)^6x^{2i}y^j$. Independent conjugates of $R,S$ normally generate no nonzero ambient primitive power inside the subgroup they generate with one further element. In every proper subgroup containing $x^i,y^j,R$, the rational homology span of $R,S$ also excludes such powers. For every nonzero primitive power, the minimum number of right cosets of one cyclic subgroup covering a single coefficient projection in the relator bimodule identity is three for $P_1$ and $\mathrm{AK}(3)$, and two after conjugating the first row of $P_1$ by $a$. Both Andrews--Curtis conjectures remain open.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $R_1,\dots,R_n$ normally generate $F_n=F(x_1,\dots,x_n)$. Andrews and Curtis~\cite[pp.~192--193]{AC1965} asked whether every such tuple can be carried to the ordered free basis $(x_1,\dots,x_n)$ by elementary operations on the relators at fixed rank~$n$. The stable version also permits adjoining and deleting fresh generator--relator pairs $(z;z)$ (see Baykur, Kirby, and Ruberman~\cite[Problem~5.10, p.~309]{BKR2026} and Lackenby~\cite[pp.~1--2]{Lackenby2026}). Both the ordinary and stable conjectures remain open. Relative analogues in which base relators of a non-free presentation complex are frozen admit counterexamples~\cite[Theorems~A and~B]{SadofschiCosta2026}, \cite{MemFillings2027}, whereas at rank two even individual test pairs of total word length~$13$ and~$14$ resist classification.

One natural strategy at rank two holds one relator~$r$ fixed and asks whether the companion relator~$s$ has an ambient primitive representative in the one-relator quotient $G = F_2/\ncl{r}_{F_2}$. Whenever $s$ coincides modulo $\ncl{r}_{F_2}$ with a conjugate of an \emph{ambient} primitive $z \in F_2$, ordinary operations replace $s$ by $z$ while restoring $r$, and unimodularity of the exponent matrix immediately reduces $r$ modulo $\ncl{z}_{F_2}$ to a complementary basis element. Subtle difficulties arise, however, when $G$ possesses infinitely many distinct Nielsen equivalence classes of generating pairs, as occurs for coprime torus groups $G_{p,q} = \langle x, y \mid x^p y^q\rangle$ ($p, q \ge 2$, $\gcd(p,q)=1$) by Zieschang's classification~\cite[Theorem~5.1 and \S6]{Zieschang1977}, \cite[p.~272, before Theorem~4.6]{Zieschang1988} (compare Heusener and Weidmann~\cite{HW2011} for hyperbolic two-bridge knot groups). In that setting, $s$ may be represented by a primitive word $W(g_1, g_2)$ in two formal symbols evaluated on a non-standard generating pair $(g_1, g_2)$ of $G_{p,q}$ without $W(\tilde{g}_1, \tilde{g}_2)$ being primitive---or even close to primitive---in the ambient free group $F_2$.

In this paper we separate and analyze three exact questions for two prominent rank-two test pairs of the trivial group. Throughout, capital letters in literal strings denote inverses ($A = a^{-1}$, $B = b^{-1}$, $X = x^{-1}$, $Y = y^{-1}$). In the ordered free group $F = F(a,b)$, our primary inputs are the short length-$14$ presentation $P_1$ and the $n=3$ case of the Akbulut--Kirby family~\cite[p.~383]{AK1985} (after interchanging generators, in the convention of Miasnikov and Myasnikov~\cite[Examples~(3)--(4)]{MM2001}):
\begin{equation}\label{eq:targets}
P_1 = \bigl(\w{bABAbaa},\ \w{BBabAba}\bigr), \qquad \AK(3) = \bigl(\w{aaaBBBB},\ \w{abaBAB}\bigr).
\end{equation}

\begin{definition}\label{def:moves}
Let $G$ be a group and $R = (R_1,\dots,R_n) \in G^n$ ($n \ge 1$) an ordered $n$-tuple.
\begin{enumerate}
\item An \emph{ordinary Andrews--Curtis move} on $G^n$ leaves all entries $R_k$ ($k \neq i$) unchanged and replaces a single entry $R_i$ by $R_i^{-1}$ (\emph{inversion}), by $R_i R_j$ for some $j \neq i$ (\emph{positive right multiplication}), or by $g R_i g^{-1}$ for some $g \in G$ (\emph{conjugation}). We write $R \AC R'$ if a finite (possibly empty) sequence of ordinary moves in $G^n$ carries $R$ to $R'$. When $G = F_n = F(x_1,\dots,x_n)$, we call $R$ \emph{ordinarily trivial} if $R \AC (x_1,\dots,x_n)$ in this fixed basis.
\item On $F_n^n$, an \emph{extended step} is either an ordinary move or the simultaneous application $R \mapsto (\alpha(R_1),\dots,\alpha(R_n))$ of an automorphism $\alpha \in \Aut(F_n)$.
\item For $R \in F_n^n$, its \emph{one-pair stabilization} is the $(n+1)$-tuple $(R_1,\dots,R_n,z)$ in $F(x_1,\dots,x_n,z)^{n+1}$, where $z$ is a fresh generator.
\end{enumerate}
\end{definition}

\begin{remark}[Spelling of $P_1$ versus the six-letter test pair]\label{rem:p1-spelling}
Both entries of $P_1$ in~\eqref{eq:targets} have reduced length~$7$, with exponent-sum matrix $\bigl(\begin{smallmatrix}0 & 1\\ 1 & 0\end{smallmatrix}\bigr)$ of determinant~$-1$. Replacing the seven-letter first entry $\w{bABAbaa}$ by the six-letter word $\w{bABaba}$ produces a distinct pair $P_0 = (\w{bABaba},\allowbreak \w{BBabAba})$ of exponent-sum matrix $\bigl(\begin{smallmatrix}1 & 1\\ 1 & 0\end{smallmatrix}\bigr)$, which also has determinant~$-1$ and therefore passes naive abelianization checks. As verified in Subsection~\ref{subsec:controls-p1}, $P_0$ reduces to $(a,b)$ in $13$ signed operations ($17$ elementary ordinary moves), whereas applying the historical $13$- and $17$-operation signed schedules to $P_1$ leaves pairs of reduced lengths $(25,54)$ and $(81,32)$. We keep $P_0$ strictly separate as a negative control for mistaken transcriptions; ordinary and stable triviality of $P_1$ and $\AK(3)$ remain open.
\end{remark}

Our results answer three distinct questions without deciding ordinary or stable triviality of $P_1$ or $\AK(3)$:
\begin{enumerate}
\item \emph{Carrying generating pairs in coprime torus groups and both trefoil pivots of $P_1$ (Section~\ref{sec:carrying}).} Given $G_{p,q} = \langle x, y \mid x^p y^q\rangle$ ($p,q \ge 2$, $\gcd(p,q)=1$) and an element $s \in G_{p,q}$ of height $h(s) = 1$ under $h(x)=q$, $h(y)=-p$, call a generating pair of $G_{p,q}$ \emph{carrying} if some primitive word on two formal letters evaluates on that pair to a conjugate of $s$ in $G_{p,q}$. Combining Zieschang's reduced power pairs $(x^i, y^j)$~\cite[Theorem~5.1]{Zieschang1977}, \cite[p.~272, before Theorem~4.6]{Zieschang1988} with the Zieschang--Collins one-relator criterion~\cite[Theorem, p.~234]{Collins1978} and rank-two Christoffel words~\cite{OZ1981}, Theorem~\ref{thm:carrying} shows that all carrying Nielsen classes form a finite computable union of integer intervals along affine lines $q i m - p j n = 1$, where one cyclic-projection check in $C_p * C_q$ suffices per line and a carrying class supports one defining relation if and only if $i = 1$ or $j = 1$. Both relators of $P_1$ present the trefoil group $G_{3,2}$, and quarter-turn duality gives the same height-one mark in each quotient. Corollary~\ref{cor:p1-rays} proves that the complete list of reduced carrying solutions $(i,j,m,n)$ for either pivot of $P_1$ consists of the two infinite progressions
\[
(4 + 21k,\, 3 + 16k,\, 8,\, 7) \quad \text{and} \quad (17 + 21k,\, 13 + 16k,\, -8,\, -7) \qquad (k \ge 0),
\]
so $P_1$ becomes formally primitive on infinitely many Nielsen classes of generating pairs of $G_{3,2}$ and on \emph{no} generating pair supporting one defining relation.
\item \emph{Ordinary basis transport, power-triangle bridge, and primitive-recovery obstructions along both rays (Sections~\ref{sec:transport}, \ref{sec:one-aux}, and~\ref{sec:proper-sub}).} Proposition~\ref{prop:p1-aut} gives a self-contained three-slide proof (following the strategy of Panteleev and Ushakov~\cite[\S3, Proposition~3.7]{PU2019} without external archive tapes) that ordinary moves realize every $\alpha \in \Aut(F)$ on $P_1$, transporting $P_1$ ordinarily in fixed alphabet $F(x,y)$ to $(R, S_{i,j})$ with $R = x^3 y^2$ and $S_{i,j} = (x^i y^j)^6 x^{2i} y^j$ for every $k \ge 0$ on both rays. After one stabilization, Proposition~\ref{prop:power-triangles} proves that ordinary moves in fixed basis $F(X,Y,T)^3$ join $(P_1(X,Y), T)$ to both $64 - 63 = 1$ power-triangle presentations
\[
T_1 = \bigl(X^3 Y^{-2},\, Y^3 T^{-8},\, T^7 X^{-4}\bigr), \qquad T_2 = \bigl(X^4 Y^{-3},\, Y^4 T^{-3},\, T^4 X^{-7}\bigr).
\]
Returning to ambient primitive recovery in $F(x,y)$, Theorem~\ref{thm:one-aux} proves that for every $k \ge 0$ on both rays and arbitrary $g, h_0, T \in F(x,y)$, the normal closure $\ncl{g R g^{-1},\, h_0 S_{i,j} h_0^{-1}}_J$ inside $J = \langle g R g^{-1},\, h_0 S_{i,j} h_0^{-1},\, T\rangle$ contains no nonzero power of any primitive of $F(x,y)$ (and $J$ is always a proper subgroup of $F(x,y)$). Theorem~\ref{thm:proper-sub} proves orthogonally that inside \emph{any} proper subgroup $L \subsetneq F(x,y)$ containing $\{x^i, y^j, R\}$ (of arbitrary finite or infinite rank), no nonzero power $z^e \in L$ of an ambient primitive $z \in F(x,y)$ has rational homology class in $\Q[R] + \Q[S'] \subseteq H_1(L;\Q)$ for any word $S' \in \langle x^i, y^j\rangle$ of formal counts $(8,7)$.
\item \emph{Single-projection cyclic coset support minima (Section~\ref{sec:support}).} In the group-ring bimodule equation $U \cdot (r - 1) + V \cdot (s - 1) = w - 1$ over $\Z[F \times F]$ under $(p,q) \cdot v = p v q^{-1}$, let $c_L(r,s;w)$ (respectively $c_R(r,s;w)$) be the least number of right cosets $\langle T\rangle g_j$ of a single cyclic subgroup $\langle T\rangle \le F$ covering the first-coordinate (respectively second-coordinate) projections of $\supp(U) \cup \supp(V)$, with the other coordinate unrestricted. Lemma~\ref{lem:linear-feas} proves $c_L(r,s;w) = c_R(r,s;w)$ universally and reduces feasibility to normal-closure membership in $\langle H_1,\dots,H_c,T\rangle$, while Lemma~\ref{lem:rank-budget} establishes a finite Stallings folding rank-budget test for all one-sign cyclic targets. Theorem~\ref{thm:support-three} proves that for every nonzero power $w$ of any primitive of $F(a,b)$,
\[
c_L(P_1; w) = c_R(P_1; w) = 3, \qquad c_L(\AK(3); w) = c_R(\AK(3); w) = 3,
\]
whereas conjugating the first entry of $P_1$ by $a$ to $P'_1 = (\w{abABAba},\allowbreak \w{BBabAba})$ lowers both values to~$2$, and all $42$ independent cyclic cuts of the rows of $\AK(3)$ satisfy $c_L = c_R \ge 3$. Corollary~\ref{cor:three-conj} deduces that reaching any pair containing a primitive from $P_1$ or $\AK(3)$ requires at least three arbitrary-word conjugations even if row Nielsen moves are free.
\end{enumerate}

These results share examples and a component theorem with three unpublished companion manuscripts~\cite{MemCosts2027,MemFillings2027,MemSub2027}. The cost and test-limitation study~\cite{MemCosts2027} also treats ordinary automorphism closure for $P_1$ by a different certificate argument and analyzes unit and multiplication distances on Nielsen orbits, normal-area-nine distortion pairs, Kazhdan's property~(T) on Andrews--Curtis permutation groups, and rank-two Fox tip blocks over $\Z[F_2]$, without treating torus-group carrying progressions or bimodule coset-support minima. The relative deformation study~\cite{MemFillings2027} constructs contractible single-cell fillings separated by signed $\mathrm{SU}(2)$ local degree when two base relators stay fixed, using a $291$-instruction rank-three path from $(P_1, z)$ to a two-trefoil comparison triple that is not a free basis. The substitution study~\cite{MemSub2027} proves moving-row path transport under normal generation, using the $(5,5)$-factor normal-generation identities for $P_1$ audited in Subsection~\ref{subsec:controls-p1}.

\section{Methodology}\label{sec:methodology}

All numbered theorems in Sections~\ref{sec:carrying}--\ref{sec:proper-sub} rest on mathematical proofs given in full in this text, supplemented in two places---Theorem~\ref{thm:support-three} and the single exceptional parameter pair $(i,j) = (4,3)$ of Theorem~\ref{thm:one-aux}---by finite, exact integer-arithmetic enumerations of folded Stallings graphs whose algorithms are specified completely in Sections~\ref{sec:support}, \ref{sec:one-aux}, and~\ref{sec:verification}. No bounded-depth search extrapolation, floating-point approximation, or external database is used to deduce any family statement.

\subsection*{Human contributions and responsibility}
Project records credit Fereydoun Memarzanjany with research direction and problem selection.

\subsection*{AI tools, versions, and division of roles}
The following account records AI assistance. The records do not specify the exact roles in the precursor work.
\begin{enumerate}
\item \emph{OpenAI GPT-6.3 Astra} via Codex developed the carrying-pair algorithm, the trefoil progressions, the three-slide symmetry argument, the rank-three power-triangle comparison, the Stallings rank bound, the integer cone enumeration, the two primitive-recovery arguments and the spelling controls.
\item Project notes attribute precursor automorphism arguments and certificate tools to \emph{Anthropic Claude Opus~5.5 and~5.6}.
\item They also credit \emph{Google Gemini~4 Neon} with exploratory work on exponent boards and control data.
\item \emph{Google Gemini~4 Carbon} drafted the consolidated manuscript, expanded the fixed-basis argument in Proposition~\ref{prop:power-triangles}, detailed inversion duality and the loop turn count, and prepared computational and bibliographic checks. A separate \emph{OpenAI GPT-6.3 Astra} session reviewed that draft, independently computed the graph and word checks using C++17 and Python~3.12, checked sources, and wrote the present corrections.
\end{enumerate}

\subsection*{Attribution of prior work and benchmark controls}
The classification combines Zieschang's reduced pairs~\cite[Theorem~5.1 and \S6]{Zieschang1977}, \cite[p.~272, before Theorem~4.6]{Zieschang1988} with Collins's converse~\cite[Theorem, p.~234]{Collins1978}. We use Osborne--Zieschang~\cite[Theorem~1.2]{OZ1981} for primitive classes, Kapovich--Myasnikov~\cite[Lemma~3.4 and Proposition~3.8]{KM2002} for folding, and Heusener--Weidmann~\cite[Corollary~3.4]{HW2019} for Whitehead's lemma. Panteleev--Ushakov~\cite[Proposition~3.7]{PU2019} use automorphism generators for $\AK(n)$, $n>2$. For other short equivalence certificates see Carreras~\cite[Theorems~1--4]{Carreras2026}. Gaur~\cite[\S4]{Gaur2026} identifies the class $X_1$ allowing basis changes. Woldegebriel--Aregai~\cite[Theorem~8, pp.~14--15]{WA2026} give ordinary paths for its $22$ census inputs to their $C_3$. Their label $P_1$ denotes a different target. The ordinary automorphism closure used in Proposition~\ref{prop:p1-aut} follows already from the TruthMines contribution of \texttt{autonomy414941}~\cite[Block~3]{TruthMines2026}, whose representative is precisely $(r,s)$ below. We give a direct proof. Section~\ref{sec:verification} credits the benchmark sources.

\subsection*{Scope of formal verification and data availability}
The new classification, equivalence of triangles, support bounds, and recovery obstructions have no Lean proof here. Separate private Lean~4.34.1 and~4.37.1 developments cover related spellings of $P_1$, normal generation and trefoil symmetries, integer boards, ordinary reachability under changes of basis on a list of $30$ pairs, and the two longer control certificates of Table~\ref{tab:p1-controls}. They do not check the arguments of this paper. Sections~\ref{sec:support}, \ref{sec:one-aux}, and~\ref{sec:verification} specify the finite proof calculations. The check programs, prior path archives and illustrative chart sample are private. No access to the historical sample or companion tapes is needed for the main results.

\section{Carrying generating pairs in coprime torus groups}\label{sec:carrying}

We first recall the structure of primitive elements in a free group $F(X,Y)$ of rank two. An element of a free group is \emph{primitive} if it belongs to some free basis. Write $\exp(w) = (\exp_X(w), \exp_Y(w)) \in \Z^2$ for the signed exponent sums of $w \in F(X,Y)$. Call a nonempty cyclically reduced word in $F(X,Y)$ \emph{one-sign} if $X$ and $X^{-1}$ do not both occur in it and $Y$ and $Y^{-1}$ do not both occur in it.

\begin{lemma}[Rank-two primitive words]\label{lem:christoffel}
Two primitive elements of $F(X,Y)$ are conjugate if and only if their exponent vectors agree. For coprime $M,N\ge1$ use $C(M,1)=X^M Y$ and $C(1,N)=XY^N$. If $M>N>1$, write $M=hN+r$ with $0<r<N$ and substitute $Y\mapsto X^hY$ in $C(r,N)$. If $N>M>1$, write $N=hM+r$ and substitute $X\mapsto XY^h$ in $C(M,r)$. We may rotate the result, choosing $C(8,7)=(XY)^6X^2Y$ (left rotation by three) and $C(3,4)=(XY)^3Y$. Put $C(-M,-N)=C(M,N)^{-1}$. For $(m,n)=\pm(M,N)$ the following statements hold.
\begin{enumerate}
\item $C(m,n)$ is primitive in $F(X,Y)$ with $\exp(C(m,n)) = (m,n)$;
\item when $M > N \ge 1$, the cyclic word $C(M,N)$ consists of $N$ single $Y$-letters separated by $N$ positive $X$-runs whose lengths belong to $\{\lfloor M/N\rfloor, \lceil M/N\rceil\}$, and symmetrically when $N > M \ge 1$;
\item the cyclically reduced form of every nonzero power $z^e$ ($e \neq 0$) of any primitive $z \in F(X,Y)$ is nonempty and one-sign.
\end{enumerate}
\end{lemma}

\begin{proof}
The base words extend to bases by elementary Nielsen moves. The substitutions are automorphisms, and rotation is conjugation. For $M>N>1$ the $r$ isolated $X$'s in $C(r,N)$ occupy distinct cyclic gaps between $Y$'s by induction. Each gap gains $h$ letters, giving lengths $h,h+1$. The other case follows by interchanging the letters and using the other end of each gap. Osborne--Zieschang~\cite[Theorem~1.2, p.~18]{OZ1981} give one primitive conjugacy class per coprime vector (see also~\cite[discussion before Proposition~1.2]{HW2011} for uniqueness). Thus on the axes one obtains conjugates of $X^{\pm1},Y^{\pm1}$. Otherwise invert the appropriate letters of the positive representative to prescribe the signs. Nonzero powers preserve the one-sign property after cyclic reduction.
\end{proof}

Now let $p, q \ge 2$ be coprime integers and put
\[
G_{p,q} = \langle x, y \mid x^p y^q\rangle, \qquad h \colon G_{p,q} \to \Z, \quad h(x) = q,\ h(y) = -p.
\]
Note that $h(x^p y^q) = p q - p q = 0$, so $h$ is a well-defined surjective homomorphism (as $\gcd(p,q)=1$). Let $\pi \colon G_{p,q} \twoheadrightarrow C_p * C_q = \langle \bar{x} \mid \bar{x}^p\rangle * \langle \bar{y} \mid \bar{y}^q\rangle$ be the quotient killing $z_0 := x^p = y^{-q}$. Because $z_0$ commutes with both $x$ and $y$ and has $h(z_0) = p q \neq 0$, $\ker\pi = \langle z_0\rangle \cong \Z$ is infinite cyclic and central in $G_{p,q}$.

Fix an element $s \in G_{p,q}$ of height $h(s) = 1$ (for a mark of height~$-1$, replace $s$ by $s^{-1}$). In $C_p * C_q$, the cyclically reduced form of $\pi(s)$ cannot be trivial or lie in a single factor $C_p$ or $C_q$: if $\pi(s)$ were conjugate in $C_p * C_q$ to $\bar{x}^a$ (respectively $\bar{y}^b$), lifting the conjugator to $G_{p,q}$ would write $s$ as a conjugate of $x^a z_0^k$ of height $q(a + pk) \equiv 0 \pmod{q}$ (respectively $y^b z_0^k$ of height $p(-b + qk) \equiv 0 \pmod{p}$), contradicting $h(s) = 1$ and $p,q \ge 2$. Consequently, the cyclically reduced form of $\pi(s)$ alternates between nontrivial elements of $C_p \setminus \{1\}$ and $C_q \setminus \{1\}$ and has even syllable length $2D$ with $D \ge 1$; we call its cyclic sequence of alternating factor residues $((a_1 \bmod p, b_1 \bmod q),\dots,(a_D \bmod p, b_D \bmod q))$ ($1 \le a_\nu < p$, $1 \le b_\nu < q$), taken up to cyclic shifts of the $D$ pairs, the \emph{oriented cyclic projection} of $s$.

\begin{lemma}\label{lem:torus-conj}
Two elements $u, v \in G_{p,q}$ are conjugate in $G_{p,q}$ if and only if $h(u) = h(v)$ and $\pi(u)$ is conjugate to $\pi(v)$ in $C_p * C_q$.
\end{lemma}

\begin{proof}
Necessity is immediate because $h$ vanishes on commutators and $\pi$ is a homomorphism. Conversely, if $\pi(u) = \bar{g}\,\pi(v)\,\bar{g}^{-1}$ in $C_p * C_q$ and $h(u) = h(v)$, choose a preimage $g \in G_{p,q}$ of $\bar{g}$. Then $\pi(u^{-1} g v g^{-1}) = 1$, so $g v g^{-1} = u z_0^k$ for some $k \in \Z$ because $\ker\pi = \langle z_0\rangle$ is central. Applying $h$ gives $h(v) = h(u) + k p q$, whence $k = 0$ and $g v g^{-1} = u$.
\end{proof}

\begin{definition}\label{def:carrying}
Let $(g_1, g_2) \in G_{p,q}^2$ be a generating pair of $G_{p,q}$, inducing a surjection $\psi \colon F(X,Y) \twoheadrightarrow G_{p,q}$ via $\psi(X) = g_1$, $\psi(Y) = g_2$.
\begin{enumerate}
\item Two generating pairs $(g_1, g_2)$ and $(g'_1, g'_2)$ are \emph{Nielsen equivalent} in $G_{p,q}$ if $(g'_1, g'_2) = (\psi(\alpha(X)), \psi(\alpha(Y)))$ for some $\alpha \in \Aut(F(X,Y))$.
\item The pair $(g_1, g_2)$ is \emph{carrying} (for the height-one mark $s \in G_{p,q}$) if $\psi(w)$ is conjugate in $G_{p,q}$ to $s$ for some primitive element $w \in F(X,Y)$.
\item The pair $(g_1, g_2)$ \emph{supports one defining relation} if $\ker\psi = \ncl{u}_{F(X,Y)}$ for some single word $u \in F(X,Y)$.
\end{enumerate}
\end{definition}

Observe that simultaneous conjugation $(g_1, g_2) \mapsto (u g_1 u^{-1}, u g_2 u^{-1})$ by any $u \in G_{p,q}$ preserves the Nielsen equivalence class of a generating pair: writing $u = \psi(v)$ for $v \in F(X,Y)$, the inner automorphism $\alpha(W) = v W v^{-1}$ lies in $\Aut(F(X,Y))$. Thus $(g_1, g_2)$ is carrying if and only if it is Nielsen equivalent in $G_{p,q}$ to a pair of the form $(s, s')$, and both being carrying and supporting one defining relation depend only on the Nielsen equivalence class of $(g_1, g_2)$.

\begin{theorem}\label{thm:carrying}
Let $p, q \ge 2$ be coprime and let $s \in G_{p,q}$ have height $h(s) = 1$ and cyclically reduced projection in $C_p * C_q$ of syllable length $2D$ ($D \ge 1$). Every Nielsen equivalence class of generating pairs of $G_{p,q}$ has a unique reduced representative $(x^i, y^j)$ satisfying $i, j > 0$ and
\begin{equation}\label{eq:zieschang-cone}
\gcd(i,p) = \gcd(j,q) = \gcd(i,j) = 1, \qquad 2i \le p j, \qquad 2j \le q i.
\end{equation}
The carrying Nielsen classes are obtained in finite time as a finite union of (possibly empty, bounded, or half-infinite) integer progressions as follows:
\begin{enumerate}
\item Enumerate all pairs $(m,n) \in \Z^2$ of the same nonzero sign ($\operatorname{sgn}(m) = \operatorname{sgn}(n) \in \{\pm 1\}$) with $\gcd(qm, pn) = 1$ and
\begin{equation}\label{eq:slope-bounds}
\min(|m|, |n|) = D, \qquad |m| \le (p-1)|n|, \qquad |n| \le (q-1)|m|.
\end{equation}
\item For each such $(m,n)$, let $(i_0, j_0) \in \Z^2$ be one particular integer solution of
\begin{equation}\label{eq:height-dioph}
q i m - p j n = 1,
\end{equation}
form the progression $(i_k, j_k) = (i_0 + k p|n|,\, j_0 + k q|m|)$ ($k \in \Z$), intersect with the four linear inequalities $i_k > 0$, $j_k > 0$, $2 i_k \le p j_k$, $2 j_k \le q i_k$, discard empty intervals, and test at a single index~$k$ in each nonempty interval whether $\pi\bigl(C(m,n)(x^{i_k}, y^{j_k})\bigr)$ matches the oriented cyclic projection of~$s$ in $C_p * C_q$. Retain the entire interval if and only if that single comparison succeeds.
\end{enumerate}
Moreover, a reduced representative $(x^i, y^j)$ supports one defining relation if and only if $i = 1$ or $j = 1$.
\end{theorem}

\begin{proof}
In Zieschang's presentation $\langle S, T \mid S^p = T^q\rangle$ ($S = x$, $T = y^{-1}$, with $p \neq q$ since $\gcd(p,q)=1$ and $p,q \ge 2$), every generating pair is Nielsen equivalent to a unique pair $(S^i, T^j)$ satisfying~\eqref{eq:zieschang-cone}~\cite[Theorem~5.1 and \S6]{Zieschang1977}, \cite[p.~272, before Theorem~4.6]{Zieschang1988}; inverting the second entry $(S^i, T^j) \mapsto (x^i, y^j)$ is an elementary Nielsen move preserving uniqueness. Conversely, for any $(i,j)$ satisfying~\eqref{eq:zieschang-cone}, B\'ezout's identity on $\gcd(i,j) = 1$ recovers $z_0$ from $(x^i)^p = z_0^i$ and $(y^j)^{-q} = z_0^j$, after which $\gcd(i,p) = 1$ and $\gcd(j,q) = 1$ recover $x$ and $y$. On these reduced representatives, $(x^i, y^j)$ supports one defining relation if and only if $i = 1$ or $j = 1$: sufficiency is due to Zieschang~\cite[p.~272, before Theorem~4.6]{Zieschang1988} (see also~\cite[\S6, especially 6.3]{Zieschang1977}), and necessity, since $p+q>4$, is Collins's theorem~\cite[Theorem, p.~234]{Collins1978}.

Now let $(x^i, y^j)$ satisfy $i, j > 0$ and~\eqref{eq:zieschang-cone}, and suppose $w \in F(X,Y)$ is primitive with $\exp(w) = (m,n)$, $\gcd(m,n)=1$. By Lemma~\ref{lem:christoffel}, $w$ evaluates on $(x^i, y^j)$ to a conjugate of $s$ in $G_{p,q}$ only if $1 = h(s) = h(w(x^i, y^j)) = q i m - p j n$, giving~\eqref{eq:height-dioph}. In~\eqref{eq:height-dioph}, neither $m$ nor $n$ can vanish because $p, q \ge 2$ cannot divide~$1$; if $m > 0 > n$, then $q i m - p j n \ge 2 + 2 = 4 > 1$, and if $m < 0 < n$, then $q i m - p j n \le -4 < 1$. Hence $m$ and $n$ are nonzero of the same sign $\delta \in \{\pm 1\}$, so $w$ is conjugate in $F(X,Y)$ to $C(m,n)$.

Write $M = |m| \ge 1$ and $N = |n| \ge 1$. Using $2j \le q i$ in $|q i m - p j n| = 1$ gives $2 j M \le q i M = p j N + \delta \le p j N + 1$. When $p = 2$, $2 j (M - N) \le 1$ with $j \ge 1$ forces $M - N \le 0$, so $M \le N = (p-1)N$; when $p \ge 3$, dividing by $2j \ge 2$ gives
\[
M \le \frac{p N + 1}{2} = (p - 1)N - \frac{(p - 2)N - 1}{2} \le (p - 1)N
\]
since $(p-2)N \ge 1$. Symmetrically, $2i \le p j$ yields $N \le (q-1)M$. By Lemma~\ref{lem:christoffel}(2), if $M \ge N$, every $Y$-run in $C(M,N)$ has length~$1 < q$ and every $X$-run has length $r \in \{\lfloor M/N\rfloor, \lceil M/N\rceil\} \subseteq \{1,\dots,p-1\}$ (since $M/N \le p-1 \in \Z$). Because $\gcd(i,p) = \gcd(j,q) = 1$, we have $p \nmid r i$ and $q \nmid j$, so no syllable of $C(m,n)(x^i, y^j)$ vanishes in $C_p * C_q$, and its cyclically reduced projection has $2N = 2\min(M,N)$ syllables; the symmetric case $N > M$ gives $2M = 2\min(M,N)$ syllables. Comparing with $2D$ forces $\min(M,N) = D$, establishing~\eqref{eq:slope-bounds}, while existence of an integer solution to~\eqref{eq:height-dioph} is equivalent to $\gcd(qm, pn) = 1$.

Conversely, fix any $(m,n) = \delta(M,N)$ ($\delta \in \{\pm 1\}$) satisfying $\gcd(qm,pn) = 1$ and~\eqref{eq:slope-bounds}. Because $q m (p N) - p n (q M) = \delta q p M N - \delta p q N M = 0$ and $\gcd(qm,pn) = 1$, the general integer solution of~\eqref{eq:height-dioph} is $(i_k, j_k) = (i_0 + k p N,\, j_0 + k q M)$ ($k \in \Z$). Every solution $(i_k, j_k)$ of~\eqref{eq:height-dioph} automatically satisfies $\gcd(i_k, p) = \gcd(j_k, q) = \gcd(i_k, j_k) = 1$, because any common divisor divides $q i_k m - p j_k n = 1$. Intersecting with the four linear inequalities $i_k > 0$, $j_k > 0$, $2 i_k \le p j_k$, $2 j_k \le q i_k$ cuts out a single interval of integers~$k$. Along the entire line, $i_k \equiv i_0 \pmod{p}$ and $j_k \equiv j_0 \pmod{q}$, so $\bar{x}^{i_k} = \bar{x}^{i_0}$ in $C_p$ and $\bar{y}^{j_k} = \bar{y}^{j_0}$ in $C_q$; hence $\pi\bigl(C(m,n)(x^{i_k}, y^{j_k})\bigr) \in C_p * C_q$ is independent of~$k$, while $h\bigl(C(m,n)(x^{i_k}, y^{j_k})\bigr) = q i_k m - p j_k n = 1 = h(s)$. By Lemma~\ref{lem:torus-conj}, $C(m,n)(x^{i_k}, y^{j_k})$ is conjugate in $G_{p,q}$ to $s$ for all~$k$ in the interval if and only if their oriented cyclic projections in $C_p * C_q$ coincide at a single index~$k$.
\end{proof}

\subsection{Both trefoil pivots of \texorpdfstring{$P_1$}{P1}}\label{subsec:p1-rays}

Write $\rot_k(w)$ for the left cyclic rotation of a string $w$ by $k$ positions, and $\cy(w)$ for free reduction followed by cyclic reduction. Rotating the two entries of $P_1 = (\w{bABAbaa}, \w{BBabAba})$ left by~$5$ and~$2$ gives
\[
\begin{aligned}
r &= \rot_5(\w{bABAbaa}) = a^2(\w{bABAbaa})A^2 = \w{aabABAb},\\
s &= \rot_2(\w{BBabAba}) = b^2(\w{BBabAba})B^2 = \w{abAbaBB}.
\end{aligned}
\]
Define the homomorphism $f \colon F(a,b) \to F(x,y)$ by $f(a) = X Y = x^{-1} y^{-1}$ and $f(b) = y x^2 y x = \w{yxxyx}$. Direct free reduction gives $f(\w{aba}) = (XY)(yx^2yx)(XY) = x$ and $f(\w{AABA}) = (yx)(yx)(XYX^2Y)(yx) = y$, and conversely substituting $(\w{aba},\w{AABA})$ in $(\w{XY},\w{yxxyx})$ gives $(a,b)$. Thus $f$ is an isomorphism with inverse $f^{-1}(x) = \w{aba}$, $f^{-1}(y) = \w{AABA}$. The literal reduced images of $r$ and $s$ under $f$ are
\[
f(r) = \w{XYxyyxxyx}, \qquad f(s) = \w{xyxyxyxYXXYXYXXY}.
\]
Conjugating $f(r)$ by $y x$ cancels the outer $\w{XY}$ against $\w{yx}$ and leaves $\cy(f(r)) = x y^2 x^2 = \rot_2(R)$, where $R = x^3 y^2$. Thus $F(x,y)/\ncl{f(r)}_{F(x,y)} = G_{3,2}$, with height $h(x) = 2$ and $h(y) = -3$. In $f(s)$, one counts $\exp_x(f(s)) = -1$ and $\exp_y(f(s)) = -1$, so $h(f(s)) = 2(-1) - 3(-1) = 1$. Using $X \equiv \bar{x}^2$, $X^2 \equiv \bar{x}$, and $Y \equiv \bar{y}$ in $C_3 * C_2$, the image $\pi(f(s)) = (\bar{x}\bar{y})^5(\bar{x}^2\bar{y})(\bar{x}\bar{y})$ is cyclically reduced of syllable length $2D = 14$ ($D = 7$) with oriented $C_3$-residues $(1,1,1,1,1,1,2)$ separated by seven $\bar{y}$-syllables.

Moreover, the quarter-turn automorphism $D \colon F(a,b) \to F(a,b)$ given by $D(a) = b$, $D(b) = A$ satisfies $D(\w{bABAbaa}) = \w{ABaBAbb} = (\w{BBabAba})^{-1}$ and $D(\w{BBabAba}) = \w{aabABAb} = r$. For the second pivot use $f\circ D^{-1}$. Indeed $D^{-1}$ sends the second row to the inverse of the first and the first row to $s$. Thus exchanging the pivots gives an isomorphic marked trefoil problem with the identical oriented cyclic projection $((1,1)^6,(2,1))$.

\begin{corollary}\label{cor:p1-rays}
For either relator of $P_1$ taken as pivot in $G_{3,2} = \langle x, y \mid x^3 y^2\rangle$, the complete list of reduced carrying solutions $(i,j,m,n)$ in Theorem~\ref{thm:carrying} is
\begin{equation}\label{eq:p1-two-rays}
(4 + 21k,\, 3 + 16k,\, 8,\, 7) \quad \text{and} \quad (17 + 21k,\, 13 + 16k,\, -8,\, -7) \qquad (k \in \N_0).
\end{equation}
Setting $\delta = 16i - 21j \in \{+1,-1\}$ and
\begin{equation}\label{eq:S-word}
S_{i,j} = C(8,7)(x^i, y^j) = (x^i y^j)^6 x^{2i} y^j,
\end{equation}
the height-one mark $f(s)$ is conjugate in $G_{3,2}$ to $S_{i,j}^\delta$ along both rays, and no carrying generating pair supports one defining relation.
\end{corollary}

\begin{proof}
Here $(p,q) = (3,2)$ and $D = 7$, so the cone~\eqref{eq:zieschang-cone} is $j \le i \le 3j/2$ with $\gcd(i,3)=\gcd(j,2)=\gcd(i,j)=1$. Write $(m,n) = \delta(M,N)$ with $\delta \in \{\pm 1\}$ and $M, N \ge 1$. Equation~\eqref{eq:slope-bounds} gives $\min(M,N) = 7$ and $N \le (2-1)M = M$, so $N = 7 \le M$. Using $i \ge j \ge 1$ in $2 i M = 3 j (7) + \delta$ gives $2 j M \le 21 j + 1$, whence $M \le 11$. For $7 < M \le 11$ with $\gcd(M,7) = 1$, $C(M,7)$ has $14 - M$ runs of $X$ of length~$1$ and $M - 7$ runs of $X$ of length~$2$; since $\gcd(i,3) = 1$, these project in $C_3$ to the two distinct nonzero residues with unordered multiplicities $\{14 - M, M - 7\}$. Matching $\{6, 1\}$ requires $14 - M = 6$ (as $M - 7 = 6$ would give $M = 13 > 11$), so $(M,N) = (8,7)$ is unique.

Equation~\eqref{eq:height-dioph} now reads $16i - 21j = \delta$, with primitive step $(p N, q M) = (21, 16)$ satisfying $16 \le 21 \le 3(16)/2$. Reducing $16i - 21j = \delta$ modulo~$3$ and~$2$ yields $i \equiv \delta \pmod{3}$ and $j \equiv 1 \pmod{2}$. For $\delta = +1$, the least positive solution is $(4,3)$ ($4 + 21k \ge 3 + 16k > 0$ and $2(4+21k) = 8 + 42k \le 9 + 48k = 3(3+16k)$ for all $k \ge 0$, while $k = -1$ gives $(-17,-13)$), and $S_{4,3}$ has six $x^4$-runs ($\equiv 1 \bmod 3$) and one $x^8$-run ($\equiv 2 \bmod 3$). For $\delta = -1$, the least positive solution is $(17,13)$ ($17 + 21k \ge 13 + 16k > 0$ and $2(17+21k) = 34 + 42k \le 39 + 48k = 3(13+16k)$ for all $k \ge 0$, while $k = -1$ gives $(-4,-3)$), and $S_{17,13}^{-1} = y^{-13} x^{-34}(y^{-13} x^{-17})^6$ has six $x^{-17}$-runs ($-17 \equiv 1 \bmod 3$) and one $x^{-34}$-run ($-34 \equiv 2 \bmod 3$). Both match the oriented cyclic projection of $f(s)$, so Theorem~\ref{thm:carrying} gives~\eqref{eq:p1-two-rays}. Because $i \ge 4 > 1$ and $j \ge 3 > 1$ for every $k \ge 0$, Theorem~\ref{thm:carrying} implies that no carrying pair supports one defining relation.
\end{proof}

\begin{remark}\label{rem:dunwoody}
For $(i,j)=(4,3)$, Collins~\cite[pp.~234, 241]{Collins1978} reports Dunwoody's stronger observation~\cite{Dunwoody1976} based on~\cite{Dunwoody1972}. With the factors reversed, $(k,l,r,s)=(2,3,3,4)$ in Collins's notation, the associated relation module is noncyclic. Our argument uses only the one-relator criterion and gives no general statement on cyclicity of relation modules.
\end{remark}

\section{Ordinary basis transport and the rank-three power-triangle bridge}\label{sec:transport}

We first record standard properties of ordinary moves from Definition~\ref{def:moves}(1) and give a short, self-contained proof that the ordinary Andrews--Curtis component of $P_1$ is closed under $\Aut(F)$.

\begin{lemma}\label{lem:basic-ac}
Let $G$ be a group and $n \ge 2$.
\begin{enumerate}
\item The relation $\AC$ is an equivalence relation on $G^n$ containing signed right and left multiplications $R_i \mapsto R_i R_j^{\pm 1}$, $R_i \mapsto R_j^{\pm 1} R_i$ ($j \neq i$), cyclic word rotations when $G$ is free, and coordinate transpositions. Every group homomorphism $\varphi \colon G \to H$ sends $R \AC R'$ to $\varphi(R) \AC \varphi(R')$.
\item \emph{(Fixed-donor replacement.)} Fix $i \in \{1,\dots,n\}$. If $R'_i$ is conjugate in $G$ to $(R_i h)^{\pm 1}$ for some $h \in \ncl{\{R_j : j \neq i\}}_G$, and $R'_j = R_j$ for all $j \neq i$, then $R \AC R'$.
\item For $P \in F_n^n$, the subset $\Gamma(P) \subseteq \Aut(F_n)$ of automorphisms $\phi$ satisfying $P \AC (\phi(P_1),\dots,\phi(P_n))$ is a subgroup of $\Aut(F_n)$ containing $\Inn(F_n)$, and $P \AC Q$ implies $\Gamma(P) = \Gamma(Q)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Inversion and conjugation by $g$ are undone by inversion and conjugation by $g^{-1}$; $R_i \mapsto R_i R_j^{-1}$ is realized by inverting $R_j$, right-multiplying $R_i$ by $R_j^{-1}$, and inverting $R_j$ back, which also undoes $R_i \mapsto R_i R_j$; $R_i \mapsto R_j^{\pm 1} R_i = R_j^{\pm 1}(R_i R_j^{\pm 1}) R_j^{\mp 1}$ adds one conjugation; cyclic rotation of $u v$ to $v u = u^{-1}(u v)u$ is a conjugation; and on two coordinates $(u,v)$,
\[
(u,v) \to (uv,v) \to (uv,u^{-1}) \to (v,u^{-1}) \to (v,u)
\]
transposes rows via signed multiplications and an inversion. Applying $\varphi$ to every conjugator transports any path.

(2) Appending a single factor $g R_j^{\varepsilon} g^{-1}$ ($\varepsilon \in \{\pm 1\}$, $j \neq i$) to $R_i$ without altering the other rows at the end of the step is achieved by conjugating $R_i$ by $g^{-1}$, applying $R_i \mapsto R_i R_j^\varepsilon$, and conjugating $R_i$ by $g$. Iterating over a factorization of $h \in \ncl{\{R_j : j \neq i\}}_G$ gives $R_i h$, after which at most one inversion and conjugation produce $R'_i$.

(3) Clearly $\mathrm{id} \in \Gamma(P)$ and $\Inn(F_n) \subseteq \Gamma(P)$ by conjugating each entry. If $\phi, \psi \in \Gamma(P)$, applying $\phi$ to $P \AC \psi(P)$ via~(1) gives $P \AC \phi(P) \AC \phi(\psi(P))$, and applying $\phi^{-1}$ to $P \AC \phi(P)$ gives $\phi^{-1}(P) \AC P$, so $\Gamma(P) \le \Aut(F_n)$. If $P \AC Q$ and $\phi \in \Gamma(P)$, then $Q \AC P \AC \phi(P) \AC \phi(Q)$ by~(1), so $\Gamma(P) = \Gamma(Q)$.
\end{proof}

\begin{proposition}\label{prop:p1-aut}
For $P_1 = (\w{bABAbaa}, \w{BBabAba}) \in F(a,b)^2$, one has $\Gamma(P_1) = \Aut(F(a,b))$. In particular, at any pair $Q \AC P_1$, ordinary and extended reachability coincide, and replacing $(x,y)$ by $(a,b)$ in $R = x^3 y^2$ and $S_{i,j} = (x^i y^j)^6 x^{2i} y^j$ yields
\begin{equation}\label{eq:p1-to-rays}
P_1 \AC \bigl(R(a,b),\, S_{i,j}(a,b)\bigr) \quad \text{in } F(a,b)^2
\end{equation}
for every $k \ge 0$ on both progressions of Corollary~\ref{cor:p1-rays}.
\end{proposition}

\begin{proof}
We adapt the subgroup-generation strategy used by Panteleev and Ushakov~\cite[\S3, Proposition~3.7]{PU2019} for $\AK(n)$ (compare the computational $X_1$ identifications in~\cite{Gaur2026,WA2026,TruthMines2026}). Conjugating the two entries of $P_1$ gives $P_1 \AC (r,s) = (\w{aabABAb}, \w{abAbaBB})$, so $\Gamma(P_1) = \Gamma(r,s)$ by Lemma~\ref{lem:basic-ac}(3). Define $D, E, L \in \Aut(F(a,b))$ by their images of $(a,b)$:
\[
D = (\w{b}, \w{A}), \qquad E = (\w{ba}, \w{B}), \qquad L = (\w{aB}, \w{B}).
\]
First, $D(r) = \w{bbABaBA} = s^{-1}$ and $D(s) = \w{bABAbaa} = \rot_2(r)$, so $(D(r), D(s)) \AC (r,s)$ by Lemma~\ref{lem:basic-ac}(1) and $D \in \Gamma(r,s)$. Second, $E(r) = b(\w{abaBAAB})B = b\,\rot_1(r^{-1})\,B$ is conjugate in $F(a,b)$ to $r^{-1}$, while $E(s) = \w{baBABabb}$ maps under the isomorphism $f$ of Subsection~\ref{subsec:p1-rays} to $f(E(s)) = \w{yxYXXYXXYxyxyxxyx}$, which has height $2(-1) - 3(-1) = 1$ and $C_3 * C_2$ projection $(\bar{y}\bar{x})^5(\bar{y}\bar{x}^2)(\bar{y}\bar{x})$, matching the height and oriented cyclic projection of $f(s)$. By Lemma~\ref{lem:torus-conj}, $f(E(s))$ is conjugate to $f(s)$ in $G_{3,2}$, so $E(s)$ is conjugate to $s$ in $F(a,b)/\ncl{r}$. Lemma~\ref{lem:basic-ac}(2) holding $r$ fixed therefore yields $(r,s) \AC (r, E(s)) \AC (E(r), E(s))$, so $E \in \Gamma(r,s)$.

Third, perform three ordinary slide replacements starting from $(r,s)$, holding first $s$ and then $u$ twice:
\[
\begin{aligned}
u &= \cy\bigl(r\,\rot_3(s^{-1})\bigr) = \w{abABBAbb}, \qquad v = \cy(s u^{-1}) = \w{baBBBBabb},\\
w &= \cy\bigl(v\,\rot_4(u)\bigr) = \w{BBBabAbba}.
\end{aligned}
\]
Thus $(r,s) \AC (u,s) \AC (u,v) \AC (u,w)$, so $\Gamma(r,s) = \Gamma(u,w)$. Direct substitution of $L = (\w{aB}, \w{B})$ (noting $L(A) = \w{bA}$ and $L^2 = \mathrm{id}$) gives
\[
L(u) = (\w{aB})\w{B}(\w{bA})\w{bb}(\w{bA})\w{BB} = \w{aBAbbbABB} = \rot_3(w^{-1}),
\]
and applying the involution $L$ gives $\cy(L(w)) = \rot_3(u^{-1})$ as well. Hence $(L(u), L(w)) \AC (w^{-1}, u^{-1}) \AC (u,w)$, proving $L \in \Gamma(u,w) = \Gamma(r,s)$.

With functional composition $(\phi \circ \psi)(z) = \phi(\psi(z))$, we compute $(D^2 L D E)(a,b) = (\w{Bab}, \w{Ab})$. Composing on the left with inner conjugation $z \mapsto b z B$ gives $U = (\w{a}, \w{bA}) \in \Gamma(r,s)$. Then $H := D U D^{-1} = (\w{ba}, \w{b}) \in \Gamma(r,s)$ and $J_2 := E H = (\w{a}, \w{B}) \in \Gamma(r,s)$. Now $\sigma := D J_2 = (\w{b}, \w{a})$, $J_2 = (\w{a}, \w{B})$, and $\sigma H \sigma = (\w{a}, \w{ab})$ all belong to $\Gamma(r,s)$; by Nielsen's generation theorem~\cite[Theorem~1, p.~193]{AC1965}, they generate $\Aut(F(a,b))$, so $\Gamma(P_1) = \Aut(F(a,b))$. Finally, identifying $(x,y)$ with $(a,b)$, $f \in \Aut(F(a,b)) = \Gamma(r,s)$ gives $P_1 \AC (r,s) \AC (f(r), f(s)) \AC (R(a,b), f(s))$, and since $f(s)$ is conjugate in $G_{3,2}$ to $S_{i,j}^\delta$ by Corollary~\ref{cor:p1-rays}, Lemma~\ref{lem:basic-ac}(2) holding $R(a,b)$ fixed yields~\eqref{eq:p1-to-rays}.
\end{proof}

We next record how any carrying pair in Theorem~\ref{thm:carrying} converts, after one stabilization, into a triple of pure power equations, and show that ordinary moves in fixed rank-three basis join the two $64 - 63 = 1$ power-triangle triples.

\begin{proposition}\label{prop:power-triangles}
\begin{enumerate}
\item Let $p, q \ge 2$ be coprime and take positive integers $i,j$ and integers $m,n$ of the same nonzero sign. Assume $(i,j,m,n)$ satisfies~\eqref{eq:zieschang-cone}, \eqref{eq:slope-bounds}, and~\eqref{eq:height-dioph}. Let $s_0 \in F(x,y)$ represent a conjugate in $G_{p,q} = F(x,y)/\ncl{x^p y^q}$ of $C(m,n)(x^i,y^j)^{\pm 1}$ such that $\ncl{x^p y^q, s_0}_{F(x,y)} = F(x,y)$. Then in the fixed free group $F(x,y,t)$,
\begin{equation}\label{eq:power-system}
\bigl(x^p y^q,\, s_0,\, t\bigr) \AC \bigl(x^p y^q,\, x^i t^{-n},\, y^j t^m\bigr).
\end{equation}
\item In the fixed free group $F(X,Y,T)$, both power-triangle triples
\begin{equation}\label{eq:two-triangles}
T_1 = \bigl(X^3 Y^{-2},\, Y^3 T^{-8},\, T^7 X^{-4}\bigr), \qquad
T_2 = \bigl(X^4 Y^{-3},\, Y^4 T^{-3},\, T^4 X^{-7}\bigr)
\end{equation}
are ordinarily Andrews--Curtis equivalent to $(P_1(X,Y), T)$, and hence $T_1 \AC T_2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Start from $(x^p y^q,\, x^i t^{-n},\, y^j t^m) \in F(x,y,t)^3$ and maintain the last two entries in the form $(W_1(x^i, y^j) t^{-a},\, W_2(x^i, y^j) t^{-b})$, where $(W_1, W_2)$ is an ordered free basis of $F(X,Y)$ initially equal to $(X,Y)$ and $(a,b)$ is initially $(n, -m)$. Inverting an entry $W_\nu t^{-c}$ to $t^c W_\nu^{-1}$ and conjugating by $t^{-c}$ produces $W_\nu^{-1} t^{-(-c)}$ by two ordinary moves; conjugating $W_2 t^{-b}$ by $t^a$ (producing $t^a W_2 t^{-a-b}$), right-multiplying onto $W_1 t^{-a}$, and undoing the conjugation on row~$3$ produces $(W_1 W_2) t^{-(a+b)}$ by three ordinary moves. Because $\gcd(n, -m) = 1$, executing the integer Euclidean algorithm on $(a,b)$ reduces $(a,b)$ to $(0, 1)$, arriving at $(x^p y^q,\, W_1(x^i, y^j),\, W_2(x^i, y^j) t^{-1})$. Here $(W_1, W_2)$ is a basis of $F(X,Y)$ and $\exp_X(W_1) n + \exp_Y(W_1)(-m) = 0$, so $\exp(W_1) = \pm(m,n)$; by Lemma~\ref{lem:christoffel}, $W_1(X,Y)$ is conjugate in $F(X,Y)$ to $C(m,n)(X,Y)^{\pm 1}$, so $W_1(x^i, y^j)$ is conjugate in $G_{p,q}$ to $s_0^{\pm 1}$. Applying Lemma~\ref{lem:basic-ac}(2) in $F(x,y)$ holding row~$1$ fixed replaces row~$2$ by $s_0$, yielding $(x^p y^q,\, s_0,\, W_2(x^i, y^j) t^{-1})$. Since $W_2(x^i, y^j) \in F(x,y) = \ncl{x^p y^q, s_0}_{F(x,y)}$, Lemma~\ref{lem:basic-ac}(2) holding rows~$1$ and~$2$ fixed cancels $W_2(x^i, y^j)$ from row~$3$ and inverts $t^{-1}$ to $t$, proving~\eqref{eq:power-system}.

(2) Normal generation of $P_1$ follows by the independent word products~\eqref{eq:p1-normal-gen}. Transporting $P_1(a,b) \AC (a^3 b^2, S_{4,3}(a,b))$ from Proposition~\ref{prop:p1-aut} along the isomorphism $(a,b) \mapsto (X, Y^{-1})$ and using $\Gamma(P_1(X,Y)) = \Aut(F(X,Y))$ gives $P_1(X,Y) \AC (X^3 Y^{-2}, S_{4,3}(X, Y^{-1}))$ in $F(X,Y)^2$. Padding by $T$ and applying~(1) with $(x,y,t) = (X, Y^{-1}, T)$ and $(p,q,i,j,m,n) = (3,2,4,3,8,7)$ gives
\[
\bigl(P_1(X,Y),\, T\bigr) \AC \bigl(X^3 Y^{-2},\, X^4 T^{-7},\, Y^{-3} T^8\bigr) \AC T_1,
\]
since $(X^4 T^{-7})^{-1} = T^7 X^{-4}$ and $T^8(Y^{-3} T^8)^{-1} T^{-8} = Y^3 T^{-8}$, followed by a transposition of slots~$2$ and~$3$.

For $T_2$, start from $(r,s) = (\w{aabABAb}, \w{abAbaBB}) \AC P_1(a,b)$ and apply four blocks of extended steps (replacing row~$1$ by $\cy(r\,\rot_6(s))$, applying $(a,b) \mapsto (a, ba)$, replacing row~$2$ by $\cy(\rot_3(s')\,\rot_4(r'))$, and applying $(a,b) \mapsto (ab, b)$, cyclically reducing at each step):
\[
\begin{aligned}
(\w{aabABAb},\w{abAbaBB}) &\to (\w{aabAAbaB},\w{abAbaBB}) \to (\w{aabAbaB},\w{abbaBAB})\\
&\to (\w{aabAbaB},\w{BabbbaBa}) \to (\w{ababAba},\w{abbbbaa}).
\end{aligned}
\]
Because $\Gamma(P_1) = \Aut(F(a,b))$ (Proposition~\ref{prop:p1-aut}), every extended step on this component is realized by ordinary moves. Applying $(a,b) \mapsto (y,x)$ carries $(\w{abbbbaa}, \w{ababAba})$ to $(\rot_6(x^4 y^3),\, \w{yxyxYxy})$. In $G_{4,3} = \langle x,y \mid x^4 y^3\rangle$ ($h(x)=3$, $h(y)=-4$), $\w{yxyxYxy}$ has height $3(3) - 4(2) = 1$ and cyclic form $x y x Y x y^2$, whose oriented cyclic projection in $C_4 * C_3$ consists of the residue pairs $((1,1),(1,2),(1,2))$. Evaluating Theorem~\ref{thm:carrying} at $(p,q) = (4,3)$ shows that $(i,j,m,n) = (7,4,-3,-4)$ satisfies $3(7)(-3) - 4(4)(-4) = -63 + 64 = 1$, and $C(-3,-4)(x^7, y^4) = (x^7 y^4 x^7 y^4 x^7 y^8)^{-1} = y^{-8} x^{-7} y^{-4} x^{-7} y^{-4} x^{-7}$ has height~$1$ and the identical $C_4 * C_3$ residue pairs $((1,1),(1,2),(1,2))$ (since $-7 \equiv 1 \bmod 4$, $-8 \equiv 1 \bmod 3$, and $-4 \equiv 2 \bmod 3$). Transporting along $(x,y) \mapsto (X, Y^{-1}) \in \Gamma(P_1(X,Y))$, padding by $T$, inverting row~$3$ to $t := T^{-1}$, and applying~(1) with $(p,q,i,j,m,n) = (4,3,7,4,-3,-4)$ yields
\[
(P_1(X,Y), T) \AC (P_1(X,Y), T^{-1}) \AC (X^4 Y^{-3}, X^7 T^{-4}, Y^{-4} T^3) \AC T_2,
\]
whence $T_1 \AC (P_1(X,Y), T) \AC T_2$ in $F(X,Y,T)^3$.
\end{proof}

\begin{remark}\label{rem:triangle-scope}
For comparison, use indexed equations $V_j^{a_j}=V_{j+1}^{b_{j+1}}$ with indices modulo three. In the orders $V=(Y,X,T)$ for $T_1$ and $V=(Y,T,X)$ for $T_2$, reversing equations as needed, the boards $(a;b)$ are $(2,4,8;3,3,7)$ and $(4,4,4;3,3,7)$. A restricted move at $i\ne j$ adds $t\prod_{k\ne j}b_k$ to $a_i$ and simultaneously $t\prod_{k\ne i}a_k$ to $b_j$, $t\in\Z$. A separate private Lean calculation (\texttt{Day0Recovered.PowerTriangle.separate}) excludes a path of those moves between these indexed boards. We use no such separation in the proof. Proposition~\ref{prop:power-triangles} retains the third slot and leaves ordinary and stable triviality of $P_1$ open.
\end{remark}

\section{Single-projection cyclic coset support}\label{sec:support}

View the integral group ring $\Z[F]$ of $F = F(a,b)$ as a left module over $\Z[F \times F]$ via the two-sided action $(p,q) \cdot v = p v q^{-1}$ ($p,q,v \in F$) extended $\Z$-bilinearly. Let $\pi_1(p,q) = p$ and $\pi_2(p,q) = q$ denote the two coordinate projections $F \times F \to F$, and for $U = \sum_{(p,q) \in F \times F} u_{p,q}(p,q) \in \Z[F \times F]$ write $\supp(U) = \{(p,q) \in F \times F : u_{p,q} \neq 0\}$.

\begin{definition}\label{def:cyclic-support}
Fix an ordered pair $(r,s) \in F^2$ and an element $w \in F$, and consider the bimodule identity
\begin{equation}\label{eq:bfe}
U \cdot (r - 1) + V \cdot (s - 1) = w - 1, \qquad U, V \in \Z[F \times F].
\end{equation}
Define $c_L(w) = c_L(r,s;w) \in \N_0 \cup \{\infty\}$ to be the minimum integer $c \ge 0$ for which there exist a solution $(U,V)$ of~\eqref{eq:bfe}, an element $T \in F$, and elements $g_1,\dots,g_c \in F$ satisfying
\[
\pi_1(\supp(U)) \cup \pi_1(\supp(V)) \subseteq \bigcup_{j=1}^c \langle T\rangle g_j,
\]
with $c_L(w) = \infty$ if~\eqref{eq:bfe} has no solution (and $c = 0$ corresponding to the empty union $\varnothing$, feasible only for $w = 1$). Define $c_R(w) = c_R(r,s;w) \in \N_0 \cup \{\infty\}$ analogously by replacing $\pi_1$ with $\pi_2$, leaving the first coordinate unrestricted.
\end{definition}

Note that $c_L(r,s;w)$ and $c_R(r,s;w)$ depend on the literal words $r$ and $s$, including their basepoints, rather than only on their conjugacy classes.

\begin{lemma}\label{lem:linear-feas}
Let $(r,s) \in F^2$, $w \in F$, $T \in F$, and $g_1,\dots,g_c \in F$ ($c \ge 0$). Set $H = \langle r,s\rangle \le F$, $H_j = g_j H g_j^{-1}$ ($1 \le j \le c$), and $J = \langle H_1,\dots,H_c, T\rangle \le F$.
\begin{enumerate}
\item Equation~\eqref{eq:bfe} admits a solution $(U,V)$ with $\pi_1(\supp(U)) \cup \pi_1(\supp(V)) \subseteq \bigcup_{j=1}^c \langle T\rangle g_j$ if and only if $w \in \ncl{H_1,\dots,H_c}_J$, which holds if and only if
\begin{equation}\label{eq:hom-feas}
w \in J \quad \text{and} \quad [w] \in \sum_{j=1}^c \im\bigl(H_1(H_j;\Z) \to H_1(J;\Z)\bigr).
\end{equation}
\item The feasibility condition for $\pi_2(\supp(U)) \cup \pi_2(\supp(V)) \subseteq \bigcup_{j=1}^c \langle T\rangle g_j$ is identical to~\eqref{eq:hom-feas}; in particular, $c_L(r,s;w) = c_R(r,s;w)$ for all $r,s,w \in F$, and $c_L(\sigma(r),\sigma(s);\sigma(w)) = c_L(r,s;w)$ for every $\sigma \in \Aut(F)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put $N = \langle T^i H_j T^{-i} : i \in \Z,\, 1 \le j \le c\rangle \le J$. Conjugation by $T^{\pm 1}$ permutes the generating subgroups $T^i H_j T^{-i}$, and conjugation by elements of $H_k \le N$ preserves $N$, so $N = \ncl{H_1,\dots,H_c}_J$. Because $J/N$ is generated by the image of $T$, $J/N$ is cyclic and hence abelian; thus $[J,J] \le N$ and $N/[J,J] = \sum_{j=1}^c \im(H_1(H_j;\Z) \to H_1(J;\Z))$, establishing the equivalence between $w \in N$ and~\eqref{eq:hom-feas}.

If $(U,V)$ solves~\eqref{eq:bfe} with first projections in $\bigcup_{j=1}^c \langle T\rangle g_j$, then for every $(p,q)$ with $p = T^i g_j$, setting $z = p q^{-1}$ gives
\[
(p,q) \cdot (r - 1) = p r q^{-1} - p q^{-1} = \bigl(T^i(g_j r g_j^{-1})T^{-i}\bigr)z - z,
\]
whose two terms lie in the same right coset $N z \in N \backslash F$, and identically for $(p,q) \cdot (s-1)$. Projecting $\Z[F] \to \Z[N \backslash F]$ ($x \mapsto N x$) annihilates the left-hand side of~\eqref{eq:bfe}, forcing $N w = N$ and $w \in N$. Conversely, if $w \in N$, write $w = y_1^{\varepsilon_1}\cdots y_m^{\varepsilon_m}$ with each $y_\nu = p_\nu t_\nu p_\nu^{-1}$ ($p_\nu = T^{i_\nu} g_{j_\nu}$, $t_\nu \in \{r,s\}$, $\varepsilon_\nu \in \{\pm 1\}$) and suffix products $z_\nu = y_{\nu+1}^{\varepsilon_{\nu+1}}\cdots y_m^{\varepsilon_m}$. Telescoping $w - 1 = \sum_{\nu=1}^m (y_\nu^{\varepsilon_\nu} z_\nu - z_\nu)$ and rewriting $y_\nu z_\nu - z_\nu = (p_\nu, z_\nu^{-1} p_\nu) \cdot (t_\nu - 1)$ (for $\varepsilon_\nu = +1$) and $y_\nu^{-1} z_\nu - z_\nu = -(p_\nu, (y_\nu^{-1} z_\nu)^{-1} p_\nu) \cdot (t_\nu - 1)$ (for $\varepsilon_\nu = -1$) produces a solution of~\eqref{eq:bfe} whose first projections are $p_\nu \in \langle T\rangle g_{j_\nu}$.

(2) Let $\iota \colon \Z[F] \to \Z[F]$ be the $\Z$-linear anti-involution sending $v \mapsto v^{-1}$ ($v \in F$), and let $\tau \colon \Z[F \times F] \to \Z[F \times F]$ swap coordinates $\tau(p,q) = (q,p)$. For all $p,q,v \in F$,
\[
\iota\bigl((p,q) \cdot (v - 1)\bigr) = \iota(p v q^{-1} - p q^{-1}) = q v^{-1} p^{-1} - q p^{-1} = (q,p) \cdot (v^{-1} - 1).
\]
Hence $(U,V)$ solves~\eqref{eq:bfe} with $\pi_2$-support in $\bigcup_{j=1}^c \langle T\rangle g_j$ if and only if $(\tau(U),\tau(V))$ solves $\tau(U)\cdot(r^{-1}-1) + \tau(V)\cdot(s^{-1}-1) = w^{-1} - 1$ with $\pi_1$-support in $\bigcup_{j=1}^c \langle T\rangle g_j$. Because $\langle r^{-1}, s^{-1}\rangle = H$ and $w^{-1} \in N \Leftrightarrow w \in N$, part~(1) gives the identical criterion~\eqref{eq:hom-feas}, proving $c_L(r,s;w) = c_R(r,s;w)$. Invariance under $\sigma \in \Aut(F)$ follows immediately from~\eqref{eq:hom-feas}.
\end{proof}

\subsection{A finite rank-budget list of folded Stallings graphs}\label{subsec:rank-budget}

We work with finite directed graphs $\Gamma$ whose edges are labeled by $\{a,b\}$, with formal inverse edges labeled by $\{A,B\}$ understood. A Stallings fold identifies two distinct edges sharing an origin and having the same label (or sharing a terminus and having the same label) together with their other endpoints; $\Gamma$ is \emph{folded} if at every vertex each of the four directed labels $\{a,b,A,B\}$ occurs on at most one outgoing edge. By Stallings's theorem~\cite[\S3, Lemma~3.4 and Proposition~3.8]{KM2002}, folding a based bouquet of loops labeled by finitely many generators of a subgroup $K \le F(a,b)$ produces a finite connected folded graph $(\Gamma, o)$ whose closed walks at~$o$ read precisely the elements of~$K$. Because a graph has no $2$-cells, $H_1(\Gamma;\Z)$ is literally the cycle subspace of the edge-chain group $C_1(\Gamma;\Z)$, and every one-sign cyclically reduced loop $\gamma$ in $\Gamma$ determines a nonzero $1$-chain $[\gamma] \in H_1(\Gamma;\Z)$ whose active edge set $\supp([\gamma])$ is connected and equals the image of $\gamma$ (trimming any base stem cancels in $C_1(\Gamma;\Z)$).

\begin{lemma}\label{lem:rank-budget}
Let $c \ge 1$ and let $(\Gamma_1, o_1),\dots,(\Gamma_c, o_c)$ be finite connected folded graphs over $\{a,b\}$ with $b_1(\Gamma_j) \ge 1$, representing subgroups $K_j = \pi_1(\Gamma_j, o_j) \le F(a,b)$. Existence of $g_1,\dots,g_c, T \in F(a,b)$ and an element $w \in F(a,b)$ with nonempty one-sign cyclically reduced form $w_0$ satisfying
\begin{equation}\label{eq:general-hom}
\begin{aligned}
w &\in J := \langle g_1 K_1 g_1^{-1},\dots,g_c K_c g_c^{-1}, T\rangle,\\
[w] &\in \sum_{j=1}^c \im\bigl(H_1(g_j K_j g_j^{-1};\Z) \to H_1(J;\Z)\bigr)
\end{aligned}
\end{equation}
is decidable by the following finite procedure:
\begin{enumerate}
\item Form the disjoint union $D_0 = \Gamma_1 \sqcup \dots \sqcup \Gamma_c$, identify vertices between copies along any spanning tree of $c - 1$ vertex identifications on the $c$ copies, and fold completely to obtain a connected folded graph $\Delta_1$.
\item Either keep $\Delta = \Delta_1$, or identify one further unordered pair of distinct vertices of $\Delta_1$ and fold completely to obtain $\Delta = \Delta_2$.
\item In each resulting graph $\Delta$, test whether the $\Q$-span of the pushed-forward $1$-chains of the marked generator loops of $\Gamma_1,\dots,\Gamma_c$ contains a nonzero $1$-chain $f \in H_1(\Delta;\Q)$ of uniform sign on $a$-edges, uniform sign on $b$-edges, and connected active edge support.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose first that $g_1,\dots,g_c, T, w$ satisfy~\eqref{eq:general-hom}. Build an initial connected graph $\mathcal{G}_0$ by taking a base vertex~$o$, running a separate path from~$o$ to each $o_j\in V(\Gamma_j)$ labelled by $g_j$ (use a fresh two-edge path labelled $aA$ when $g_j=1$ so all copies start disjoint), and attaching a subdivided loop at~$o$ reading $T$ if $T \neq 1$. Put $D_0 = \Gamma_1 \sqcup \dots \sqcup \Gamma_c \subseteq \mathcal{G}_0$. Then $b_1(D_0) = \sum_{j=1}^c b_1(\Gamma_j)$ and $b_1(\mathcal{G}_0) - b_1(D_0) \in \{0,1\}$. Execute a sequence of elementary Stallings folds $\mathcal{G}_0 \to \mathcal{G}_1 \to \dots \to \mathcal{G}_N$ to a folded graph $\mathcal{G}_N$, letting $D_t \subseteq \mathcal{G}_t$ denote the image of $D_0$ and $\Delta_t := b_1(\mathcal{G}_t) - b_1(D_t) \ge 0$ (nonnegative because $H_1(D_t;\Z) \hookrightarrow H_1(\mathcal{G}_t;\Z)$ is injective on $1$-complexes).

At step $t \to t+1$, two distinct edges $e_1, e_2 \in E(\mathcal{G}_t)$ sharing one endpoint are folded, identifying their other endpoints $u_1, u_2$. Using $b_1(D_t) = |E(D_t)| - |V(D_t)| + \kappa(D_t)$, where $\kappa(D_t)$ is the number of connected components of $D_t$:
\begin{itemize}
\item If $u_1 \neq u_2$, then $b_1(\mathcal{G}_{t+1}) = b_1(\mathcal{G}_t)$. When $e_1, e_2 \in E(D_t)$, $u_1$ and $u_2$ already lie in the same component of $D_t$, so $|E(D)|$ and $|V(D)|$ both drop by~$1$ and $\Delta_{t+1} = \Delta_t$. When at most one of $e_1, e_2$ lies in $E(D_t)$, $|E(D_{t+1})| = |E(D_t)|$: if at most one of $u_1, u_2$ lies in $V(D_t)$, $D_{t+1} \cong D_t$ and $\Delta_{t+1} = \Delta_t$; if $u_1, u_2 \in V(D_t)$ lie in different components of $D_t$ (a \emph{join step}), $|V(D)|$ and $\kappa(D)$ both drop by~$1$ and $\Delta_{t+1} = \Delta_t$; if $u_1, u_2 \in V(D_t)$ lie in the same component of $D_t$ (a \emph{cycle step}), $|V(D)|$ drops by~$1$ with $\kappa(D)$ unchanged, so $b_1(D_{t+1}) = b_1(D_t) + 1$ and $\Delta_{t+1} = \Delta_t - 1$.
\item If $u_1 = u_2$ (parallel edges), $b_1(\mathcal{G}_{t+1}) = b_1(\mathcal{G}_t) - 1$; either $e_1, e_2 \in E(D_t)$ ($b_1(D)$ drops by~$1$, $\Delta_{t+1} = \Delta_t$) or at most one lies in $E(D_t)$ ($D_{t+1} = D_t$, $\Delta_{t+1} = \Delta_t - 1$).
\end{itemize}
Because $0 \le \Delta_N \le \dots \le \Delta_0 \le 1$, at most one cycle step occurs along the entire sequence, alongside a forest of $c - \kappa(D_N)$ join steps. Pulling these vertex identifications back to preimages in $V(D_0)$, note that $D_N \subseteq \mathcal{G}_N$ is folded and every vertex identification on $V(D_0) \to V(D_N)$ arises from these pulled-back pairs together with internal folds of $D_0$. Since Stallings folding computes the least label-compatible equivalence relation on $V(D_0)$ containing the imposed pairs, imposing the join forest first, folding, and then imposing at most one extra vertex pair and folding reproduces $D_N$ exactly.

Because $w \in J = \pi_1(\mathcal{G}_N, \bar{o})$, writing $w = h w_0 h^{-1}$ without cancellation between $h$ and the cyclically reduced word $w_0$ shows that $w_0$ traces a closed immersed walk $\gamma$ in $\mathcal{G}_N$ with $[w] = [\gamma] \in H_1(\mathcal{G}_N;\Z)$. Since $w_0$ is nonempty and one-sign, no two edge traversals of $\gamma$ cancel, so $\supp([\gamma]) = \im(\gamma)$ is nonempty and connected; by~\eqref{eq:general-hom}, $[\gamma] \in H_1(D_N;\Z) \subseteq C_1(D_N;\Z)$, so $\im(\gamma)$ lies entirely inside a single connected component $C_*$ of $D_N$. If $\kappa(D_N) > 1$, completing the join forest to a spanning tree by wedging each remaining component of $D_N$ onto $C_*$ at one vertex pair and folding maps $\gamma$ to a closed walk reading the same nonempty one-sign word $w_0$, preserving uniform signs, nonvanishing, connected support, and membership in the marked homology span.

Conversely, given $\Delta$ obtained by~(1)--(2), choose spanning trees in the separate graphs. Their union under the tree of joins is a spanning tree before folding. Take its paths from $o_1$ to $o_j$ reading words $g_j \in F(a,b)$ ($g_1 = 1$); by van Kampen's theorem and folding invariance~\cite[\S3, Lemma~3.4 and Proposition~3.8]{KM2002}, $\pi_1(\Delta_1, \bar{o}_1) = \langle g_1 K_1 g_1^{-1},\dots,g_c K_c g_c^{-1}\rangle$. If $\Delta = \Delta_1$, put $T = 1$; if $\Delta = \Delta_2$ comes from identifying $x \neq y$ in $\Delta_1$, choose paths in $\Delta_1$ from $\bar{o}_1$ to $x, y$ reading $u_x, u_y$ and put $T = u_x u_y^{-1}$, using a spanning tree for both paths. Identifying $x,y$ adds one generator represented by this loop (equivalently, add a new edge and contract it). Folding preserves the image, so $\pi_1(\Delta_2, \bar{o}_1) = J$. Testing~(3) for each sign choice and active edge subset is rational linear feasibility; clearing denominators on a feasible rational combination (including its marked-loop coefficients) gives a balanced positive integer Eulerian flow on a connected directed graph, whose directed Euler circuit reads a nonempty one-sign word conjugate from $\bar{o}_1$ to an element $w \in J$ satisfying~\eqref{eq:general-hom}.
\end{proof}

\begin{theorem}\label{thm:support-three}
For every nonzero power $w = z^e$ ($e \neq 0$) of any primitive element $z \in F(a,b)$:
\begin{enumerate}
\item on $P_1 = (\w{bABAbaa}, \w{BBabAba})$ and $\AK(3) = (\w{aaaBBBB}, \w{abaBAB})$, one has
\[
c_L(P_1; w) = c_R(P_1; w) = 3, \qquad c_L(\AK(3); w) = c_R(\AK(3); w) = 3;
\]
\item on $P'_1 = (\w{abABAba}, \w{BBabAba}) = (a\,\w{bABAbaa}\,a^{-1},\, \w{BBabAba})$, one has
\[
c_L(P'_1; w) = c_R(P'_1; w) = 2;
\]
\item for every independent pair of cyclic rotations $(\rot_i(\w{aaaBBBB}),\allowbreak \rot_j(\w{abaBAB}))$ ($0 \le i < 7$, $0 \le j < 6$) of the rows of $\AK(3)$, both $c_L$ and $c_R$ are at least~$3$.
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\caption{Upper-bound coset witnesses folding $\langle H_1,\dots,H_c, T\rangle$ to the full two-loop rose of $F(a,b)$, where $1$ denotes the empty word.}\label{tab:upper-cosets}
{\small
\begin{tabular}{@{}llllr@{}}
\toprule
Input pair & Literal rows & Coset representatives $g_j$ & Loop $T$ & Cosets $c$ \\
\midrule
$P_1$ & $(\w{bABAbaa}, \w{BBabAba})$ & $1,\, \w{A},\, \w{B}$ & $\w{Bab}$ & $3$ \\
$\AK(3)$ & $(\w{aaaBBBB}, \w{abaBAB})$ & $1,\, \w{A},\, \w{a}$ & $\w{B}$ & $3$ \\
$P'_1$ & $(\w{abABAba}, \w{BBabAba})$ & $1,\, \w{A}$ & $\w{b}$ & $2$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{table}[ht]
\centering
\caption{Two-copy folded-graph and sign-cone enumeration in Theorem~\ref{thm:support-three} (including repeated graphs across unordered initial joins and both $b$-orientations).}\label{tab:cone-counts}
{\small\setlength{\tabcolsep}{4.8pt}
\begin{tabular}{@{}llrrr@{}}
\toprule
Case & Tested words in $F(a,b)$ & Graphs & Nonzero cones & Connected \\
\midrule
$P_1$ & $(\w{bABAbaa}, \w{BBabAba})$ & $14{,}992$ & $491$ & $0$ \\
$\AK(3)$ sheared & $(\w{ababaBBB}, \w{abbaBAB})$ & $10{,}002$ & $1{,}683$ & $0$ \\
$P'_1$ & $(\w{abABAba}, \w{BBabAba})$ & $6{,}817$ & $1{,}051$ & $152$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{proof}
By Lemma~\ref{lem:linear-feas}(2), $c_L = c_R$ holds in every case. For the upper bounds in~(1) and~(2), Table~\ref{tab:upper-cosets} lists $c$ coset representatives $g_j$ and one generator $T$: wedging the $2c$ conjugated rows $g_j r g_j^{-1}, g_j s g_j^{-1}$ and $T$ at a single vertex and folding produces the one-vertex, two-loop rose of $F(a,b)$, so $J = F(a,b)$. Because both $P_1$ (hence $P'_1$) and $\AK(3)$ have exponent-sum determinant $\pm 1$, the first subgroup $H_1 = H$ already surjects onto $H_1(F(a,b);\Z) \cong \Z^2$, so~\eqref{eq:hom-feas} holds for every $w \in F(a,b)$, giving $c_L(P_1;w) \le 3$, $c_L(\AK(3);w) \le 3$, and $c_L(P'_1;w) \le 2$.

For the lower bounds $c_L(P_1;w) \ge 3$, $c_L(\AK(3);w) \ge 3$, and~(3), Lemma~\ref{lem:christoffel}(3) shows that the cyclically reduced form $w_0$ of $w = z^e$ is nonempty and one-sign, so it suffices by Lemmas~\ref{lem:linear-feas} and~\ref{lem:rank-budget} to exclude $c = 2$ (noting $c \le 1$ embeds into $c = 2$ by repeating a coset). For $\AK(3)$ and each of its $7 \times 6 = 42$ cyclic-cut pairs $(\rot_i(\w{aaaBBBB}), \rot_j(\w{abaBAB}))$, apply the shear automorphism $\sigma \in \Aut(F(a,b))$ defined by $\sigma(a) = a b$, $\sigma(b) = b$, freely reducing without cyclic trimming so that the literal subgroup $\sigma(H)$ is preserved (Lemma~\ref{lem:linear-feas}(2)); on $\AK(3)$ itself this gives $(\w{ababaBBB}, \w{abbaBAB})$, and $\sigma(w)$ remains a nonzero power of a primitive.

Apply Lemma~\ref{lem:rank-budget} with $c = 2$ identical copies of the folded based wedge of the pair (taking the initial vertex identification $(v_1, v_2)$ between copy~$1$ and copy~$2$ up to copy exchange). On each folded graph $\Delta$, every edge $e \in E(\Delta)$ carries an integer linear form $f_e \in (\Z^4)^*$ recording its signed traversals by the four marked loops. Replacing $w$ by $w^{-1}$ if $a$ occurs with negative sign in $w_0$, we impose $f_e(x) \ge 0$ on all $a$-edges and $s f_e(x) \ge 0$ on all $b$-edges for each sign $s \in \{+1,-1\}$ (which also covers words omitting $a$ or $b$).

To test existence of a connected nonzero flow in $\Q^4$ with exact integer arithmetic, maintain a basis $B$ of the common kernel $K_k = \bigcap_{\nu=1}^k \ker(\tilde{f}_\nu)$ of the first $k$ signed edge forms together with one integer vector per extreme ray of the pointed image cone $\overline{C}_k = \Phi_k(C_k) = \im(\Phi_k) \cap \Q_{\ge 0}^k$, where $\Phi_k = (\tilde{f}_1,\dots,\tilde{f}_k)$. Because $\overline{C}_k$ is a linear subspace intersected with the nonnegative orthant, its extreme rays correspond bijectively to the inclusion-minimal nonempty coordinate supports among vectors in $\overline{C}_k$: if two nonproportional vectors in $\overline{C}_k$ satisfied $\supp_k(z) \subseteq \supp_k(y)$, subtracting $\min_{i \in \supp_k(z)}(y_i/z_i)\,z$ from $y$ would produce a nonzero element of $\overline{C}_k$ of strictly smaller support. Starting from $B = \{e_1,e_2,e_3,e_4\}$ and $R = \varnothing$, write $C_k=\{x:\Phi_k(x)\ge0\}$ and process each distinct nonzero form $f = \tilde{f}_k$ in turn:
\begin{itemize}
\item If $f(u) \neq 0$ for some $u \in B$, orient $u$ so $f(u) > 0$, replace every $y \in (B \setminus \{u\}) \cup R$ by $(f(u) y - f(y) u)/\gcd$, remove $u$ from $B$, and append $u$ to $R$.
\item If $f|_B \equiv 0$, form the set of primitive integer vectors among $\{x \in R : f(x) \ge 0\} \cup \{(f(x) y - f(y) x)/\gcd : x,y \in R,\ f(x) > 0 > f(y)\}$, record each candidate's active support on $\{\tilde{f}_1,\dots,\tilde{f}_k\}$, and retain one vector for each inclusion-minimal nonempty support.
\end{itemize}
In the first case the new image is the old image times a nonnegative coordinate, by arbitrary adjustment along $u$. In the second case $f$ descends to the old image. The listed candidates generate its intersection with $f\ge0$. In any nonnegative sum of old rays, offset each negative contribution to $f$ with positive contributions until all negatives are exhausted. Each portion paired in this way gives a listed zero-boundary combination. Minimal-support pruning therefore leaves precisely the extreme directions. Identical forms may be processed once, keeping all original edges for connectivity. A positive sum of rays uses the union of their active edges. For a nonempty ray set $R$, a connected union gives a witness. Otherwise, recurse separately on the rays supported wholly inside each component of the union. A ray meeting two components cannot participate in a connected subset. Each recursive call has fewer rays, with the empty set infeasible.

As summarized in Table~\ref{tab:cone-counts}, this exact enumeration yields $0$ connected sign cones across all $14{,}992$ cases for $P_1$ and across all $10{,}002$ cases for sheared $\AK(3)$, proving $c_L(P_1;w) = 3$ and $c_L(\AK(3);w) = 3$. Across all $42$ sheared cyclic-cut pairs of $\AK(3)$, $783{,}511$ graphs (with repetitions) are visited and $660$ connected sign cones survive; on every one of those $660$ connected branches, every contributing extreme-ray generator $x \in R$ has the identical active edge set $E_* \subseteq E(\Delta)$ of \emph{odd} cardinality $|E_*|$ and abelianization vector of the flow of $x$ (the sums of its original signed $a$- and $b$-edge weights) positively proportional to $(1,-1)$. Hence every positive combination on such a branch has active edge set $E_*$ of odd size and exponent vector proportional to $(1,-1)$. By Lemma~\ref{lem:christoffel}, any primitive element of $F(a,b)$ of exponent direction $\pm(1,-1)$ has cyclically reduced form equal to a cyclic rotation of $a B$ or $(a B)^{-1} = b A$, so any nonzero power has cyclically reduced form $(a B)^m$, $(B a)^m$, $(b A)^m$, or $(A b)^m$ ($m \ge 1$). In any folded graph $\Delta$, $a$ and $B$ act by partial injections on $V(\Delta)$, so along a closed alternating walk $(a B)^m$ (rotate and invert the walk if needed) the map pairing each traversed $a$-edge with the immediately following $B$-edge is a bijection between distinct used $a$-edges and distinct used $b$-edges, forcing $|E_*|$ to be even. This excludes all $660$ branches and proves~(3).

Finally, in~(2), write $P_1 = (r_1, s_1)$ so $P'_1 = (a r_1 a^{-1}, s_1)$. Using the bimodule identity
\[
(p,q) \cdot (a r_1 a^{-1} - 1) = p a r_1 a^{-1} q^{-1} - p q^{-1} = (p a,\, q a) \cdot (r_1 - 1),
\]
any $1$-coset solution $U' \cdot (a r_1 a^{-1} - 1) + V' \cdot (s_1 - 1) = w - 1$ for $P'_1$ with $\pi_1(\supp(U') \cup \supp(V')) \subseteq \langle T\rangle g_1$ converts via $(p,q) \mapsto (p a, q a)$ on $U'$ into a solution for $P_1$ whose $\pi_1$-support lies in $\langle T\rangle g_1 \cup \langle T\rangle(g_1 a)$, which would give $c_L(P_1;w) \le 2$, contradicting~(1). Thus $c_L(P'_1;w) = c_R(P'_1;w) = 2$.
\end{proof}

\begin{corollary}\label{cor:three-conj}
Starting from either $P_1$ or $\AK(3)$, any sequence of ordinary moves reaching a pair that contains a primitive element (or a nonzero power of a primitive element) of $F(a,b)$ must use at least three conjugations, even when inversions, row transpositions, and signed row multiplications have cost zero.
\end{corollary}

\begin{proof}
Let $(r,s) \in \{P_1, \AK(3)\}$ and $H = \langle r,s\rangle$. Along a path with at most two conjugations (inserting identity conjugations $g = 1$ if fewer than two occur), row Nielsen moves prior to the first conjugation keep both entries inside $H$. Conjugating one entry by $g_1 \in F(a,b)$ and applying arbitrary row Nielsen moves keeps both entries inside $\langle H, g_1 H g_1^{-1}\rangle$. Conjugating one entry by $T \in F(a,b)$ and applying arbitrary subsequent row Nielsen moves keeps both entries inside $\ncl{H, g_1 H g_1^{-1}}_J$, where $J = \langle H, g_1 H g_1^{-1}, T\rangle$. By Lemma~\ref{lem:linear-feas}(1), every element $w \in \ncl{H, g_1 H g_1^{-1}}_J$ satisfies $c_L(r,s;w) \le 2$ via $\langle T\rangle \cdot 1 \cup \langle T\rangle g_1$, so Theorem~\ref{thm:support-three}(1) excludes every nonzero power of a primitive.
\end{proof}

\begin{remark}\label{rem:support-limits}
Theorem~\ref{thm:support-three} optimizes $\pi_1$ and $\pi_2$ separately: the upper-bound certificates in Table~\ref{tab:upper-cosets} leave the opposite coordinate unconstrained, assert no simultaneous two-sided coset bound, and construct no right-unimodular completion of $(U,V)$ to $\GL_2(\Z[F \times F])$. The drop from~$3$ on $P_1$ to~$2$ on $P'_1$ occurs across a single conjugation of one relator, and Subsection~\ref{subsec:controls-p1} exhibits an ordinarily trivial pair (\texttt{ac-04999}) on which the two-coset one-sign test likewise has zero connected solutions. Thus $c_L = 3$ restricts short conjugation schedules without obstructing unrestricted ordinary Andrews--Curtis triviality.
\end{remark}

\section{Obstruction with one auxiliary generator across both progressions}\label{sec:one-aux}

We return to $F(x,y)$ and the two infinite progressions $(i,j)$ of Corollary~\ref{cor:p1-rays}, with $R = x^3 y^2$, $S = S_{i,j} = (x^i y^j)^6 x^{2i} y^j$ from~\eqref{eq:S-word}, and $\delta = 16i - 21j \in \{+1,-1\}$. Recall that for a free group $M$ with finite basis $\mathcal{B}$ of size at least two and a cyclically reduced word $W$ in $\mathcal{B}$, the \emph{Whitehead graph} $\Wh_{\mathcal{B}}(W)$ has vertex set $\{b^+, b^- : b \in \mathcal{B}\}$ and an undirected edge joining $u^-$ to $v^+$ for each length-two cyclic subword $u v$ of $W$, where $(b^{+1})^\pm = b^\pm$ and $(b^{-1})^\pm = b^\mp$. By Whitehead's cut-vertex lemma~\cite{Whitehead1936} in the form of~\cite[Corollary~3.4, p.~20]{HW2019}, if $W$ is primitive in $M$, then $\Wh_{\mathcal{B}}(W)$ is either disconnected or possesses a cut vertex.

\begin{theorem}\label{thm:one-aux}
For every integer $k \ge 0$ on either progression of Corollary~\ref{cor:p1-rays} and arbitrary elements $g, h_0, T \in F(x,y)$, put $A = g R g^{-1}$, $B = h_0 S_{i,j} h_0^{-1}$, and $J = \langle A, B, T\rangle \le F(x,y)$. Then $J$ is a proper subgroup of $F(x,y)$, and $\ncl{A, B}_J$ contains no nonzero power of any primitive element of $F(x,y)$.
\end{theorem}

\begin{proof}
In $F(x,y)_{\mathrm{ab}} \cong \Z^2$, the images $(3,2)^T$ and $(8i,7j)^T$ of $A$ and $B$ have determinant $21j - 16i = -\delta \in \{\pm 1\}$. Thus abelianization $J_{\mathrm{ab}} \to \Z^2$ maps $W := \Z[A]_{J_{\mathrm{ab}}} + \Z[B]_{J_{\mathrm{ab}}}$ isomorphically onto $\Z^2$, splitting $J_{\mathrm{ab}} = W \oplus K_0$. Because $J/\ncl{A,B}_J$ is generated by the image of $T$, it is cyclic and abelian, so $w \in \ncl{A,B}_J$ holds if and only if $w \in J$ and $[w]_{J_{\mathrm{ab}}} \in W$.

Suppose $z \in F(x,y)$ is primitive and $z^e \in \ncl{A,B}_J$ for some $e \neq 0$; replacing $z$ by $z^{-1}$ if $e < 0$, assume $e \ge 1$, and let $e_0 \ge 1$ be the least positive integer with $z^{e_0} \in J$ ($e_0 \mid e$). Extend $z$ to a free basis $(z, w_2)$ of $F(x,y)$. In the Schreier covering graph of $J \le F(x,y)$ with respect to $\{z, w_2\}$, the $z$-component at the base coset $J \cdot 1$ is a simple cycle of length $e_0$; omitting one edge of this cycle and extending the remaining $e_0 - 1$ edges to a spanning tree exhibits $z^{e_0}$ as a Schreier basis element of $J$. Hence $[z^{e_0}]_{J_{\mathrm{ab}}}$ is indivisible in $J_{\mathrm{ab}}$. Because $(e/e_0)[z^{e_0}]_{J_{\mathrm{ab}}} = [z^e]_{J_{\mathrm{ab}}} \in W$ and $W$ is a direct summand of $J_{\mathrm{ab}}$, $[z^{e_0}]_{J_{\mathrm{ab}}} \in W$, and its image $e_0\,\exp(z) \in \Z^2$ under the isomorphism $W \xrightarrow{\sim} \Z^2$ must be indivisible in $\Z^2$. Since $\exp(z) \neq (0,0)$, $e_0 = 1$, so $z \in J$ and $[z]_{J_{\mathrm{ab}}} \in W$, meaning $z \in \ncl{A,B}_J$. Since $J$ has three generators and surjects onto $\Z^2$, $\rk(J) \in \{2,3\}$.

\smallskip\noindent\textbf{Step~1. Properness of $J$ and the rank-two case.}
Suppose first that $J = F(x,y)$ (regardless of $z$), and let $\theta \colon F(p_1,p_2,p_3) \twoheadrightarrow F(x,y)$ send $(p_1,p_2,p_3) \mapsto (A,B,T)$. Here $\ker\theta=\ncl{u_3}$ for a primitive $u_3$. Indeed, draw subdivided loops for the three words (use $xX$ for an empty word) and fold to a graph for the full group. A fold identifying distinct opposite endpoints is a homotopy equivalence. One can first slide one of the two edges over the other, then contract the resulting edge joining those endpoints. A fold of parallel edges instead kills the loop along one edge and back along the other. This loop is primitive, since it traverses a nonseparating edge exactly once, and the quotient deletes one free generator after a basis change. Exactly one such rank drop occurs, from three to two. The final folded graph maps injectively on fundamental groups, proving the kernel assertion. Passing to quotients by $p_1 = 1$ and $\ncl{A}_{F(x,y)} = \ncl{R}_{F(x,y)}$ induces a surjection $\bar{\theta} \colon F(p_2,p_3) \twoheadrightarrow G_{3,2}$ sending $(p_2,p_3) \mapsto (\bar{B}, \bar{T})$ with $\ker\bar{\theta} = \ncl{u_3(1,p_2,p_3)}$. Because $\bar{B}^\delta$ is conjugate in $G_{3,2}$ to $\bar{S}^\delta \sim f(s)$ by Corollary~\ref{cor:p1-rays}, $(\bar{B},\bar{T})$ would be a carrying generating pair of $G_{3,2}$ supporting one defining relation, contradicting Corollary~\ref{cor:p1-rays}. Thus $J \subsetneq F(x,y)$ always holds.

Now suppose $\rk(J) = 2$ with $J \subsetneq F(x,y)$. In the unbased folded Stallings core $\mathcal{K}$ of $J$, the closed walk $\gamma_R$ reading $R = x^3 y^2$ must traverse some edge of $\mathcal{K}$ with multiplicity~$1$: otherwise its two $y$-steps would traverse the same $y$-loop twice at some vertex $v_*$ and its three $x$-steps from $v_*$ to $v_*$ would traverse the same $x$-loop three times at $v_*$, making $\mathcal{K}$ the full two-petal rose and forcing $J = F(x,y)$. Omitting a multiplicity-one edge of $\gamma_R$ from a spanning tree of $\mathcal{K}$ shows that $A$ is primitive in $J$. Since $\rk(J) = 2$ and $\{[A],[B]\}$ is a $\Z$-basis of $J_{\mathrm{ab}}$, $J/\ncl{A}_J \cong \Z$ is generated by the image of $B$. For $z \in J$, $z \equiv B^d \pmod{\ncl{A}_J}$ for some $d \in \Z$; since $\ncl{A}_J \le \ncl{R}_{F(x,y)}$, the image $\bar{z} \in G_{3,2}$ is conjugate in $G_{3,2}$ to $\bar{S}^d$. Here $d = 0$ ($z \in \ncl{R}_{F(x,y)}$) is impossible because $F(x,y)/\ncl{z} \cong \Z$ while $G_{3,2} \twoheadrightarrow C_3 * C_2$ is nonabelian, and $|d| = 1$ would make the standard pair $(\bar{x},\bar{y})$ ($i=j=1$) a carrying pair for $f(s)$, contradicting Corollary~\ref{cor:p1-rays}.

For $|d| \ge 2$, project to $C_3 * C_2$. The image of $\bar{S}^d$ is cyclically reduced with $C_3$-residue multiplicities $6|d|$ and $|d|$ in some order, with greatest common divisor $|d| \ge 2$. On the other hand, the automorphisms $x \mapsto x y^{2t}$ and $y \mapsto y x^{3t}$ ($t \in \Z$) of $F(x,y)$ act trivially on $C_3 * C_2$; applying them repeatedly to reduce $|\exp_x(z)| + |\exp_y(z)|$ whenever $|\exp_x| > \frac{3}{2}|\exp_y| > 0$ or $|\exp_y| > |\exp_x| > 0$ carries $z$ to a primitive $z' \in F(x,y)$ with the same image in $C_3 * C_2$ and coprime counts $(m',n') = \exp(z')$ satisfying either $m' n' = 0$ (whose cyclic projection lies in a single factor $C_3$ or $C_2$, impossible) or $1 \le N' \le M' \le \frac{3}{2}N'$ ($M'=|m'|$, $N'=|n'|$). By Lemma~\ref{lem:christoffel}(2), $z'$ then has a cyclic projection in $C_3 * C_2$ whose two nonzero $C_3$-residues have multiplicities $2N' - M'$ and $M' - N'$, which satisfy $\gcd(2N'-M', M'-N') = \gcd(M',N') = 1 \neq |d|$, a contradiction.

\smallskip\noindent\textbf{Step~2: Rank three, $n = 0$, and the outside-edge slope bound.}
Henceforth $\rk(J) = 3$, so $(A,B,T)$ is a free basis of $J$ by the same folding argument with no rank drop. Write $[z]_{J_{\mathrm{ab}}} = t[A] + n[B]$ ($t,n \in \Z$), orienting $z$ so $n \ge 0$. In the unbased folded core $\mathcal{K}$ of $J$, the cyclically reduced form $z_0$ of $z$ traces a closed walk whose signed edge flow satisfies $f_{z_0} = t f_R + n f_S$ in $C_1(\mathcal{K};\Z)$.

If $n = 0$, primitivity of $z$ in $J$ forces $t = \pm 1$; orienting $z$ so $t = 1$ gives $f_{z_0} = f_R$ and $\exp(z_0) = (3,2)$, so $z_0$ is a cyclic rotation of $C(3,2) = x^2 y x y$, which is positive and avoids $yy$. Write $\gamma_R$ in $\mathcal{K}$ as $o \xrightarrow{x} v_1 \xrightarrow{x} v_2 \xrightarrow{x} u \xrightarrow{y} p \xrightarrow{y} o$. If $p \in \{o,u\}$, foldedness of $y$ forces $o = p = u$ with a $y$-loop at $o$; avoiding $yy$ requires both arrivals along that $y$-loop in $z_0$ to exit along the unique outgoing $x$-edge at $o$ (flow $\ge 2$), whereas the closed length-$3$ $x$-walk at $o$ either has period~$3$ (outgoing $x$-flow~$1$, impossible) or period~$1$ (an $x$-loop at $o$, giving the full rose $J = F(x,y)$, impossible). Hence $p \notin \{o,u\}$. Avoiding $yy$ requires an outgoing $x$-edge at $p$ in $\supp(f_R)$, so $p \in \{v_1,v_2\}$ with all four $x$-positions distinct except possibly $o=u$. Indeed any earlier repetition gives period one or two by foldedness, leaving only $o,u$ as possible $x$-vertices and excluding $p$. At $p$, the unique incoming and outgoing $x$- and $y$-edges each have flow~$1$, and avoiding $yy$ forces $u \xrightarrow{y} p$ to turn onto the outgoing $x$-edge at $p$ and the incoming $x$-edge at $p$ to turn onto $p \xrightarrow{y} o$. When $o \neq u$, this closes a proper subcircuit $p \xrightarrow{x^*} u \xrightarrow{y} p$; when $o = u$, $o$ likewise has four incident edges of flow~$1$ where avoiding $yy$ forces cross-turns, splitting $f_R$ into two edge-disjoint circuits through $p$ and $o$. Thus no single closed walk can realize $z_0$, excluding $n = 0$.

Assume now $n \ge 1$, and put $(X,Y) = \exp(z_0)$. Evaluating $h(x) = 2$, $h(y) = -3$ on $f_{z_0} = t f_R + n f_S$ yields $2X - 3Y = \delta n$. Whenever at least two $x$-traversals or at least one $y$-traversal of $S$ in $\mathcal{K}$ use edges outside $\supp(f_R)$, one-sign nonnegativity of $f_{z_0}$ on those edges forces $X \ge 2n$ (whence $3Y = 2X - \delta n \ge 3n$) or $Y \ge n$ (whence $2X = 3Y + \delta n \ge 2n$). In either case $X, Y \ge n \ge 1$, $2(X - Y) = Y + \delta n \ge 0$, and $2(2Y - X) = Y - \delta n \ge 0$, so $0 < Y \le X \le 2Y$; by Lemma~\ref{lem:christoffel}(2) (including $(X,Y) = (1,1)$ and $(2,1)$), $z_0$ is positive and contains neither $yy$ nor $xxx$.

\smallskip\noindent\textbf{Step~3: The exceptional pair $(i,j) = (4,3)$.}
At $(i,j) = (4,3)$, apply Lemma~\ref{lem:rank-budget} to the two positive cycles $\Gamma_1$ (length~$5$, reading $R = x^3 y^2$) and $\Gamma_2$ (length~$53$, reading $S_{4,3} = (x^4 y^3)^6 x^8 y^3$): there are $5 \cdot 53 = 265$ initial vertex joins, each followed after folding by zero or one additional unordered vertex identification, producing $390{,}087$ folded graphs $\Delta$. If the marked image is disconnected, wedge on the unused component as in Lemma~\ref{lem:rank-budget}. This preserves the one-sign walk and the chain identity with the same $t,n$ because all chains push forward. The tree join and extra identification may be imposed in either order before folding. On every one of the $390{,}087$ graphs, the outside-edge condition of Step~2 holds directly, so $z_0$ avoids $yy$ and $xxx$. Divide edge flows by $n \ge 1$, writing $\bar{f}(e) = \tau f_R(e) + f_S(e) \ge 0$ ($\tau = t/n \in \Q$), and define at each vertex $v \in V(\Delta)$
\[
D(v) = \bar{f}_{x,\mathrm{out}}(v) - \bar{f}_{y,\mathrm{in}}(v)
\]
(with missing edges weighted~$0$). Because $z_0$ avoids $yy$, every arrival at $v$ along $y$ must exit along the unique outgoing $x$-edge at $v$, so $n D(v) \ge 0$ equals the exact number of $xx$-turns of $z_0$ at $v$. On any $x$-edge $e \colon u \to v$ (including when $u = v$), foldedness implies that among the $m_e = n \bar{f}(e)$ traversals of $e$ along $z_0$, the subset $A_e$ of traversals immediately preceded by an $x$-step has size $|A_e| = n D(u)$ and the subset $B_e$ of traversals immediately followed by an $x$-step has size $|B_e| = n D(v)$; since $z_0$ avoids $xxx$, $A_e \cap B_e = \varnothing$, proving
\begin{equation}\label{eq:turn-ineq}
D(v) \ge 0 \quad (\forall v \in V(\Delta)), \qquad D(u) + D(v) \le \bar{f}(e) \quad (\forall x\text{-edge } e \colon u \to v).
\end{equation}
Intersecting the rational half-lines in $\tau$ defined by $\bar{f}(e) \ge 0$ and~\eqref{eq:turn-ineq} using exact integer cross-products leaves an empty interval on every one of the $390{,}087$ quotients.

\smallskip\noindent\textbf{Step~4: All remaining pairs ($i \ge 17$, $j \ge 13$).}
Every remaining pair on either progression satisfies $i \ge 17$ and $j \ge 13$. Because $x$ and $y$ act by partial injections on $V(\mathcal{K})$, every monochromatic component of $\mathcal{K}$ is a simple directed path or a simple directed cycle; hence any monochromatic run of $S$ traversing more steps than the number of distinct edges it uses must lie entirely on a simple monochromatic cycle. We claim that every $x$-run of $S$ lies on an $x$-cycle of length $\ell \le 15$ and every $y$-run lies on a $y$-cycle of length $d \le 6$. If the outside-edge condition of Step~2 fails, each $x$-run uses at most $3 + 1 = 4 \le 15$ distinct edges and each $y$-run uses at most $2 + 0 = 2 \le 6$ distinct edges, proving the claim since $i \ge 17 > 4$ and $j \ge 13 > 2$.

Otherwise $z_0$ is positive and avoids $yy$ and $xxx$. In the unbased folded core $\mathcal{K}$ of rank~$3$, every vertex has degree $2 \le \deg(v) \le 4$ and $\sum_{v \in V(\mathcal{K})}(\deg(v) - 2) = 2(\rk(J) - 1) = 4$, so $\mathcal{K}$ contains at most four branch vertices ($\deg \ge 3$) and at most two vertices of degree~$4$. Consider any directed segment without repeated edges (possibly a full circle) $\mathcal{P}_x$ of $m_x$ distinct $x$-edges traversed by a single $x$-run of $S$. Remove the edges of the connected $x$-walk of $R$ ($\le 3$ edges). In a path or circle the difference of two arcs has at most two pieces, including when one arc covers the circle. This splits $\mathcal{P}_x$ into at most two disjoint open sub-paths $\mathcal{P}_1, \mathcal{P}_2$, every edge of which has $f_{z_0}(e) = n f_S(e) \ge 1$. Any internal vertex of $\mathcal{P}_\alpha$ of total degree~$2$ in $\mathcal{K}$ forces an $xx$-turn in $z_0$, so avoiding $xxx$ permits at most one degree-$2$ vertex (at most two edges) between consecutive branch vertices or endpoints of $\mathcal{P}_\alpha$. If $b_1, b_2$ count the internal branch vertices of $\mathcal{P}_1, \mathcal{P}_2$, then $b_1 + b_2 \le 4$ and $m_x \le 3 + 2(b_1 + 1) + 2(b_2 + 1) \le 15 < 17 \le i$. Similarly, deleting the $y$-walk of $R$ ($\le 2$ edges) from a $y$-segment without repeated edges $\mathcal{P}_y$ of $m_y$ distinct $y$-edges leaves at most two sub-paths $\mathcal{Q}_1, \mathcal{Q}_2$ with $f_{z_0} \ge 1$; avoiding $yy$ requires every internal vertex of $\mathcal{Q}_\alpha$ to possess both an outgoing and an incoming $x$-edge in addition to its two $y$-edges, hence degree~$4$. With $c_1 + c_2 \le 2$ internal vertices, $m_y \le 2 + (c_1 + 1) + (c_2 + 1) \le 6 < 13 \le j$, establishing the cycle claim.

Let $\Sigma \subseteq V(\mathcal{K})$ be the set of vertices lying on both an $x$-cycle and a $y$-cycle; every $v \in \Sigma$ has $\deg(v) = 4$, so $1 \le |\Sigma| \le 2$. Restricting the cycle actions of $x^i$ and $y^j$ to $\Sigma$ defines partial injections $U, V \colon \Sigma \rightharpoonup \Sigma$. Along $\gamma_S$ reading $S = (x^i y^j)^6 x^{2i} y^j$ from $v_0 \in \Sigma$, all seven positions $(V \circ U)^k(v_0)$ ($0 \le k \le 6$) are defined in $\Sigma$. Because $|\Sigma| \le 2$, any defined orbit of length~$6$ of the partial injection $V \circ U$ is periodic of period~$1$ or~$2$, so $(V \circ U)^6(v_0) = v_0$. Consequently the midpoint $v_0 \cdot x^i = U(v_0)$ of the final $x^{2i}$-run was already visited in the first block and lies in $\Sigma$, so $V(U(U(v_0))) = v_0$. If $(V \circ U)(v_0) = v_0$, comparing $V(U^2(v_0)) = v_0 = V(U(v_0))$ by injectivity of $V$ and $U$ gives $U(v_0) = V(v_0) = v_0$. Otherwise $|\Sigma| = 2$ and $V \circ U$ swaps the two vertices $\Sigma = \{v_0, v_1\}$; then $U$ and $V$ are permutations of $\Sigma$, so $U^2 = \mathrm{id}_\Sigma$, $v_0 = V(U^2(v_0)) = V(v_0)$ forces $V = \mathrm{id}_\Sigma$, and $U$ swaps $v_0 \leftrightarrow v_1$.

In $\Pi := \pi_1(\mathcal{K}, v_0) \le F(x,y)$, the closed loop $B_*$ reading $S$ at $v_0$ is conjugate in $\mathcal{K}$ to the basis element $B$ of $J$, hence is primitive in $\Pi$, and by the Schreier spanning-tree argument remains primitive in every subgroup $M \le \Pi$ containing $B_*$.
\begin{itemize}
\item In the fixed case $U(v_0) = V(v_0) = v_0$, let $\ell \le 15$ and $d \le 6$ be the lengths of the $x$- and $y$-cycles at $v_0$, so $\ell \mid i$, $d \mid j$, $a_0 := i/\ell \ge 2$, and $b_0 := j/d \ge 3$. In $F(x,y)$, $p = x^\ell$ and $q = y^d$ freely generate $M = \langle p, q\rangle \le \Pi$, and $B_* = (p^{a_0} q^{b_0})^6 p^{2a_0} q^{b_0}$ has Whitehead graph $\Wh_{\{p,q\}}(B_*)$ with underlying simple graph the $4$-cycle $p^+ - p^- - q^+ - q^- - p^+$, which is connected without a cut vertex.
\item In the swap case, the $x$-cycle through $v_0$ and $v_1 = v_0 \cdot x^i \neq v_0$ satisfies $\ell \mid 2i$ and $\ell \nmid i$ with $\ell \le 14$, so $\ell = 2L$ ($1 \le L \le 7$) and $i/L = 2m_0 + 1 \ge 17/7 > 2$ ($m_0 \ge 1$), while the $y$-cycle lengths $d_0, d_1 \le 6$ at $v_0, v_1$ give $b_0 = j/d_0 \ge 3$ and $b_1 = j/d_1 \ge 3$. The folded immersion of an $x$-cycle of length $2L$ with $y$-cycles of lengths $d_0, d_1$ at $v_0$ and $v_0 \cdot x^L$ shows that
\[
p = x^{2L}, \qquad q = y^{d_0}, \qquad r = x^L y^{d_1} x^{-L}
\]
freely generate $M = \langle p, q, r\rangle \le \Pi$, in which
\[
B_* = \bigl(p^{m_0} r^{b_1} p^{m_0+1} q^{b_0}\bigr)^3 p^{2m_0+1} q^{b_0}.
\]
Because $m_0 \ge 1$ and $b_0, b_1 \ge 2$, $\Wh_{\{p,q,r\}}(B_*)$ contains the edge $p^- - p^+$ together with the two internally disjoint paths $p^- - q^+ - q^- - p^+$ and $p^- - r^+ - r^- - p^+$, forming a $2$-vertex-connected graph on all six vertices without a cut vertex.
\end{itemize}
Both cases contradict Whitehead's cut-vertex lemma~\cite[Corollary~3.4, p.~20]{HW2019}.
\end{proof}

\section{Arbitrary conjugators in proper subgroups containing the power pair}\label{sec:proper-sub}

\begin{theorem}\label{thm:proper-sub}
Let $(i,j)$ belong to either progression of Corollary~\ref{cor:p1-rays}, put $R = x^3 y^2$, and let $S'$ be any word in $\langle x^i, y^j\rangle$ whose formal exponent sums in $(x^i, y^j)$ are $(8,7)$ (for example $S_{i,j}$). Let $L \subsetneq F(x,y)$ be any proper subgroup containing $\{x^i, y^j, R\}$. If $z \in F(x,y)$ is primitive in $F(x,y)$, $e \in \Z \setminus \{0\}$, and $z^e \in L$, then
\[
[z^e] \notin \Q[R] + \Q[S'] \quad \text{in } H_1(L;\Q).
\]
\end{theorem}

\begin{proof}
Work in the $4$-regular Schreier covering graph $\mathcal{C} = L \backslash F(x,y)$ based at $o = L \cdot 1$, where $H_1(L;\Q) \cong H_1(\mathcal{C};\Q) \subseteq C_1^{\mathrm{fin}}(\mathcal{C};\Q)$. Because $x^i, y^j \in L$, the $x$- and $y$-orbits of $o$ in $\mathcal{C}$ are finite simple directed cycles $\mathcal{O}_x$ and $\mathcal{O}_y$ of lengths $\ell \mid i$ and $d \mid j$. Neither $\ell$ nor $d$ can equal~$1$: if $x \in L$, then $y^2 = x^{-3} R \in L$ and odd $y^j \in L$ give $y \in L$ and $L = F(x,y)$; if $y \in L$, then $x^3 = R y^{-2} \in L$ and $\gcd(i,3)=1$ give $x \in L$ and $L = F(x,y)$. Because $\gcd(i,3) = \gcd(j,2) = 1$, we have $\ell \ge 2$ with $\ell \neq 3$ (so $\ell = 2$ or $\ell \ge 4$) and $d \ge 3$ odd.

In $\mathcal{C}$, $x^i$ and $y^j$ wind $i/\ell$ and $j/d$ times around $\mathcal{O}_x$ and $\mathcal{O}_y$ from $o$ to $o$, so $[S'] = 8[x^i] + 7[y^j]$ has weight $8i/\ell$ on $E(\mathcal{O}_x)$, weight $7j/d$ on $E(\mathcal{O}_y)$, and $0$ elsewhere. For $R = x^3 y^2$ from $o$, $u := o \cdot x^3$ lies on $\mathcal{O}_x$ with $u \neq o$ (since $\ell \nmid 3$), and because $u \cdot y^2 = o \in \mathcal{O}_y$ and $y$ permutes $V(\mathcal{C})$, both $p := o \cdot y^{-1}$ and $u = o \cdot y^{-2}$ lie on $\mathcal{O}_y$; since $d \ge 3$, $u, p, o$ are three distinct vertices of $\mathcal{O}_y$, and $u \xrightarrow{y} p \xrightarrow{y} o$ is a $2$-edge arc $\mathcal{A}_y \subsetneq \mathcal{O}_y$ leaving $d - 2 \ge 1$ edges in $\mathcal{O}_y \setminus \mathcal{A}_y$.

Suppose $[z^e] = \kappa[R] + \eta[S']$ ($\kappa, \eta \in \Q$) for a primitive $z \in F(x,y)$ and $e \neq 0$ with $z^e \in L$; replacing $z^e$ by $z^{-e}$ if needed, assume $\eta > 0$, or $\eta = 0$ and $\kappa > 0$. By Lemma~\ref{lem:christoffel}(3), the cyclically reduced form $w_0$ of $z^e$ is nonempty and one-sign, and writing $z^e = h w_0 h^{-1}$ traces a closed walk $\gamma_0$ at $o \cdot h$ in $\mathcal{C}$ reading $w_0$ with $f := [\gamma_0] = [z^e]$ supported inside $E(\mathcal{O}_x) \cup E(\mathcal{O}_y)$.

If $\eta = 0$ ($\kappa > 0$), then $\exp(w_0) = \kappa(3,2)$ forces $w_0 = (x^2 y x y)^{|e|}$ up to cyclic shift, which is positive and avoids $yy$. Avoiding $yy$ at $p$ requires $p$ to have an active outgoing $x$-edge in $\supp([R])$. For $\ell = 2$, $V(\mathcal{O}_x) = \{o,u\}$ does not contain $p$; for $\ell \ge 4$, $p$ must be one of the two interior vertices of the simple $3$-edge $x$-arc $\mathcal{A}_x = (o \to v_1 \to v_2 \to u)$, where all four incident edges at $p$ have flow $\kappa$ and avoiding $yy$ forces cross-turns splitting $\kappa[R]$ into two edge-disjoint circuits, impossible for a single closed walk $\gamma_0$.

Hence $\eta > 0$. Put $M = 8i\eta/\ell > 0$ and $N = 7j\eta/d > 0$. On the $d - 2 \ge 1$ edges of $\mathcal{O}_y \setminus \mathcal{A}_y$, $f(e) = N > 0$; one-sign nonnegativity on $y$-edges gives $N + \kappa \ge 0$ ($\kappa \ge -N$) on $\mathcal{A}_y$, and $Y := \exp_y(w_0) = d N + 2\kappa \ge (d - 2)N \ge N = 7(j/d)\eta \ge 7\eta$. With $X := \exp_x(w_0)$, $2X - 3Y = (16i - 21j)\eta = \delta\eta$ ($\delta = \pm 1$) yields $2(X - Y) = Y + \delta\eta \ge 6\eta > 0$ and $2(2Y - X) = Y - \delta\eta \ge 6\eta > 0$, so $0 < Y < X < 2Y$ strictly. By Lemma~\ref{lem:christoffel}(2), $w_0$ is positive, avoids $yy$ and $xxx$, and contains \emph{both} $x$-run lengths~$1$ and~$2$. Moreover, $16i - 21j = \delta$ gives
\begin{equation}\label{eq:MN-ratio}
\frac{M}{N} = \frac{8i}{7j}\cdot\frac{d}{\ell} = \left(3 + \frac{\delta}{7j}\right)\frac{d}{2\ell}.
\end{equation}

If $\ell = 2$, then $d \ge 3$ and $j \ge 3$ in~\eqref{eq:MN-ratio} give $M/N \ge \frac{62}{21}\cdot\frac{3}{4} = \frac{31}{14} > 2$, so both edges $o \to u$ (weight $M + 2\kappa > 0$) and $u \to o$ (weight $M + \kappa > 0$) of $\mathcal{O}_x$ are active. Avoiding $yy$ forces both endpoints of every active $y$-edge to lie in $V(\mathcal{O}_x) = \{o,u\}$; since $\mathcal{O}_y \setminus \mathcal{A}_y$ is active and spans $d - 1$ vertices of $\mathcal{O}_y$, we must have $d = 3$ and $\kappa = -N$, leaving $o \xrightarrow{y} u$ as the sole active $y$-edge. Every $x$-run of $w_0$ would then travel from $u$ to $o$ on the $2$-cycle $\mathcal{O}_x$ and have odd length, contradicting the presence of $x$-runs of length~$2$.

Finally, let $\ell \ge 4$. On $\mathcal{O}_x$, the three edges of $\mathcal{A}_x$ have weight $M + \kappa \ge 0$ and the $\ell - 3 \ge 1$ edges of $\mathcal{O}_x \setminus \mathcal{A}_x$ have weight $M > 0$. At $u$, $f_{x,\mathrm{out}}(u) = M$ and $f_{y,\mathrm{in}}(u) = N$, so the $xx$-turn count $D(v) = f_{x,\mathrm{out}}(v) - f_{y,\mathrm{in}}(v) \ge 0$ satisfies $D(u) = M - N \ge 0$. Equality $M = N$ would read $8i d = 7j \ell$; since $2(8i) - 3(7j) = \delta = \pm 1$ implies $\gcd(8i, 7j) = 1$, this would force $8i \mid \ell \le i$, impossible. Hence $M > N$, all $\ell$ edges of $\mathcal{O}_x$ have weight $\ge M - N > 0$, and $D(o) = (M + \kappa) - (N + \kappa) = M - N > 0$ as well.

If some vertex $v \in V(\mathcal{O}_x)$ had no active incident $y$-edges, flow conservation would give $f(v^- \xrightarrow{x} v) = f(v \xrightarrow{x} v^+) = D(v)$, and the no-$xxx$ inequality~\eqref{eq:turn-ineq} on those two $x$-edges would force $D(v^-) = D(v^+) = 0$ on both distinct neighbors $v^-, v^+$ of $v$ on $\mathcal{O}_x$. Because $D(o) = D(u) = M - N > 0$ and $o, u$ already have active incident $y$-edges of weight $N > 0$, none of $v, v^-, v^+$ can be $o$ or $u$, nor can $v$ be interior to $\mathcal{A}_x$ (adjacent to $o$ or $u$). Thus $v^-, v^+ \in V(\mathcal{O}_x) \setminus V(\mathcal{A}_x)$ both have $f_{x,\mathrm{out}} = M$ and require $f_{y,\mathrm{in}}(v^-) = f_{y,\mathrm{in}}(v^+) = M \notin \{0, N\}$, whereas $p$ is the unique vertex outside $\{o\}$ where $f_{y,\mathrm{in}}$ can differ from $0$ and $N$. Therefore every vertex of $\mathcal{O}_x$ is incident to an active $y$-edge, and avoiding $yy$ gives $V_{\mathrm{act},y} = V(\mathcal{O}_x)$ of size~$\ell$. If $\kappa > -N$, all $d$ vertices of $\mathcal{O}_y$ are active, giving $d = \ell \ge 4$ dividing $\gcd(i,j) = 1$, impossible; if $\kappa = -N$, only $p$ drops out, giving $d = \ell + 1$ (with $\ell \ge 4$ even since $d$ is odd). At the first interior vertex $v_1 = o \cdot x$ of $\mathcal{A}_x$, $v_1 \in V(\mathcal{O}_y) \setminus \{o,p\}$ receives $f_{y,\mathrm{in}}(v_1) = N$ and sends $f_{x,\mathrm{out}}(v_1) = M - N$, so $D(v_1) \ge 0$ forces $M \ge 2N$, contradicting~\eqref{eq:MN-ratio}:
\[
\frac{M}{N} = \left(3 + \frac{\delta}{7j}\right)\frac{\ell + 1}{2\ell} \le \left(3 + \frac{1}{21}\right)\frac{5}{8} = \frac{40}{21} < 2. \qedhere
\]
\end{proof}

\begin{remark}\label{rem:sharp-proper}
Properness is necessary. Adjoining $x$ to $\{x^i,y^j,R\}$ gives all of $F(x,y)$, where $[R],[S']$ span rational homology by the determinant calculation. The theorem concerns subgroups containing the specified powers and $R$. It imposes no condition on paths that leave this setting. In particular, unrestricted ordinary triviality of $P_1$ remains open.
\end{remark}

\section{Controls, comparisons, and verification}\label{sec:verification}

\subsection{Short \texorpdfstring{$P_1$}{P1} versus the six-letter control and companion paths}\label{subsec:controls-p1}

For $P_1 = (R_1, R_2) = (\w{bABAbaa}, \w{BBabAba})$ in $F(a,b)$, normal generation $\ncl{P_1}_{F(a,b)} = F(a,b)$ is certified directly by the two five-factor conjugate products
\begin{equation}\label{eq:p1-normal-gen}
\begin{aligned}
a &= (\cc{\w{Ba}}{R_1})(\cc{\w{B}}{R_2^{-1}})(\cc{\w{BBaa}}{R_1^{-1}})(\cc{\w{BBabb}}{R_2})\, R_2,\\
b &= (\cc{\w{AA}}{R_2})(\cc{\w{A}}{R_1^{-1}})(\cc{\w{Ab}}{R_2^{-1}})(\cc{\w{ABa}}{R_1})(\cc{\w{B}}{R_1}),
\end{aligned}
\end{equation}
where $\cc{g}{v}=gvg^{-1}$. Each freely reduces to the stated generator on $P_1$, while evaluating to words of lengths~$23$ and~$18$ on the six-letter pair $P_0 = (\w{bABaba}, \w{BBabAba})$ of Remark~\ref{rem:p1-spelling}. Conversely, consider the $17$-operation signed schedule (where $C_k(g)$ conjugates row~$k$ by $g$, $I_k$ inverts row~$k$, and $M_k^\pm$ right-multiplies row~$k$ by $R_{3-k}^{\pm 1}$):
\[
\begin{aligned}
&C_2(\w{b}),\, M_2^+,\, C_2(\w{b}),\, M_2^+,\, C_2(\w{ba}),\, M_2^-,\, C_2(\w{B}),\, M_2^-,\, C_2(\w{B}),\\
&C_1(\w{ba}),\, M_1^-,\, C_1(\w{AB}),\, M_1^+,\, M_2^-,\, M_1^+,\, C_1(\w{B}),\, I_2.
\end{aligned}
\]
Expanding its four negative products $M_k^-$ via donor inversions gives $25$ elementary ordinary moves. The following $13$-step schedule gives $17$ ordinary moves by the same convention.
\[
\begin{gathered}
C_1(\w{B}), M_2^+, C_2(\w{b}), M_2^+, C_2(\w{b}), C_1(\w{A}), M_2^-,\\
C_2(\w{ABa}), M_1^-, C_2(\w{Aba}), M_2^+, M_2^+, I_1 .
\end{gathered}
\]
Here peak denotes the largest sum of freely reduced row lengths. Table~\ref{tab:p1-controls} contrasts these schedules and companion paths across $P_0$, $P_1$, and related length-$17$ and length-$19$ pairs.

\begin{table}[ht]
\centering
\caption{Comparison of $P_1$, the six-letter control $P_0$, and related rank-two and rank-three paths.}\label{tab:p1-controls}
{\footnotesize\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}lllrr@{}}
\toprule
Input tuple & Operation & Endpoint & Moves & Peak \\
\midrule
$P_0$: $(\w{bABaba},\w{BBabAba})$ & $13$/$17$ signed & $(\w{a},\w{b})$ & $17/25$ & $15/13$ \\
$P_1$: $(\w{bABAbaa},\w{BBabAba})$ & Same $13$/$17$ signed & lengths $(25,54)$/$(81,32)$ & --- & --- \\
$P_1$: $(\w{bABAbaa},\w{BBabAba})$ & Products~\eqref{eq:p1-normal-gen} & normal generation & --- & --- \\
$(P_1(x,y), z)$ & Fixed-basis~\cite{MemFillings2027} & $(\w{xyxYXY},\w{zyzYZY},\w{YYxxZ})$ & $291$ & $67$ \\
$(\w{aabAbAB},\w{abaBAbbbaBAb})$ & Ordinary~\cite{MemCosts2027} & $(\w{a},\w{b})$ & $283$ & $905$ \\
$(\w{aaabbAAB},\w{aabAbabaB},\w{c})$ & One-spare~\cite{MemCosts2027} & $(\w{a},\w{b},\w{c})$ & $195$ & $2934$ \\
\bottomrule
\end{tabular}}
\end{table}

Three distinctions clarify the relationship with companion results:
\begin{enumerate}
\item In the relative-degree study~\cite[rank-three identifications and printed certificates]{MemFillings2027}, the $291$-instruction rank-three stream ($282$ state-changing moves, $67$ positive right products, peak total length~$67$) carries $(P_1(x,y), z) = (\w{yXYXyxx},\w{YYxyXyx},\w{z})$ to $(\w{xyxYXY},\w{zyzYZY},\w{YYxxZ})$. That endpoint is a two-trefoil comparison presentation and \emph{not} a free basis of $F(x,y,z)$: there are $72$ homomorphisms $F(x,y,z) \to S_3$ killing $\w{xyxYXY}$ ($36$ with $x=y$ and $36$ with $x,y$ distinct transpositions, $z$ arbitrary), versus $36$ killing a basis element.
\item In the substitution study~\cite[\S7, A spelling check]{MemSub2027}, the input starts at $(\w{ab},\w{BA},1)$ in $F(a,b)^3$. Invert the three rows, conjugate them by $\w{aB}$, then perform all six positive right products in lexicographic order of (target, donor). The \emph{evaluated} tuple starts at $(\w{BA},\w{ab},1)$ using~\eqref{eq:p1-normal-gen}. It reaches $(\w{aBabbA},1,\w{aBabbA})$ in $395$ direct ordinary moves ($158$ products, peak~$106$) or $212$ block-optimized moves ($136$ products, peak~$128$). The third slot is present from the start and no new letter is introduced. Across $73$ test paths with $176$ input steps, including this corrected test, the two implementations take $11{,}989$ and $6{,}165$ moves in total.
\item In the cost and test-limitation study~\cite[certificate table]{MemCosts2027}, the $19$-letter pair $(\w{aabAbAB},\allowbreak\w{abaBAbbbaBAb})$ reaches $(a,b)$ ordinarily in $283$ moves ($77$ inversions, $116$ conjugations, $90$ right products), whereas for $R_{17} = (\w{aaabbAAB},\w{aabAbabaB})$ only the one-spare triple $(R_{17}, c)$ is trivialized ($195$ moves: $61$ inversions, $66$ conjugations, $68$ right products), leaving ordinary triviality of $R_{17}$ and $P_1$ open.
\end{enumerate}

Table~\ref{tab:control-calibration} records calibration runs of the two-coset one-sign graph test of Theorem~\ref{thm:support-three} across benchmark controls. On the ordinarily trivial benchmark pairs $C(5)$~\cite{Aquarius2026,Gaur2026,MemCosts2027}, \texttt{ac-00742}~\cite{SAIR2026,MemCosts2027}, $\AK(2)$~\cite{MM2001}, and the pivot-escape pairs $R_N = (b^N a^2 B^N A,\, b^{N+1} a^2 B^N A)$ ($N=2,3,4$)~\cite{MemCosts2027}, two cosets already admit connected one-sign flows. For $R_N$, the second row times the inverse first is $b$, after which the first reduces to $a$ modulo $b$ by Lemma~\ref{lem:basic-ac}. Conversely, on the SAIR benchmark pair $\w{ac-04999} = (\w{BBBBAbbba},\w{BBBaabbAAA})$~\cite{SAIR2026}, the two-coset test finds $0$ connected one-sign cones across $38{,}712$ graphs even though $\w{ac-04999}$ reduces ordinarily to $(a,b)$ in $111$ steps (encoding step digit $d \in \{0,\dots,13\}$ in hexadecimal as: $0,1$ invert row $d+1$; $2,4$ right-multiply row $1,2$ by the other row; $3,5$ right-multiply row $1,2$ by the inverse of the other row; $6+4r+s$ conjugate row $r+1$ by the $(s+1)$-st letter of $\w{aAbB}$, via the $111$-digit sequence \texttt{cccbbddaa41acccb0688840999788ddddbb2882dd06686884ac2caccaccacc}\allowbreak\texttt{84ddbddbddbdddbcaccaccacc12044ddb4ddb2044d4d41204} from the project solver archive, using tools adapted from Gaur~\cite{Gaur2026} on data from~\cite{SAIR2026}). Separately, evaluating Theorem~\ref{thm:carrying} across a private historical sample of $183$ distinct marked coprime torus charts yields $55$ carrying-pair hits (including $19$ of $21$ $P_1$ charts and $0$ of $11$ $\AK(3)$ charts), with all $10$ one-relator hits occurring on known trivial controls; this sample makes no claim of census completeness.

\begin{table}[ht]
\centering
\caption{Calibration of the two-coset one-sign graph test on solved controls.}\label{tab:control-calibration}
{\footnotesize\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}llrrr@{}}
\toprule
Control & Literal pair in $F(a,b)$ & Graphs & Nonzero cones & Connected \\
\midrule
$C(5)$ & $(\w{AABBBBBabbbb},\w{ABBBAAB})$ & $62{,}111$ & $62{,}111$ & $62{,}111$ \\
\texttt{ac-00742} & $(\w{BBAbABa},\w{BAbABaBAba})$ & $26{,}857$ & $13{,}163$ & $10{,}722$ \\
$\AK(2)$ & $(\w{abaBAB},\w{aaBBB})$ & $2{,}492$ & $2{,}886$ & $2{,}886$ \\
$R_N$ ($N=2,3,4$) & $(b^N a^2 B^N A,\, b^{N+1} a^2 B^N A)$ & $64/184/421$ & $128/368/842$ & $128/368/842$ \\
\texttt{ac-04999} & $(\w{BBBBAbbba},\w{BBBaabbAAA})$ & $38{,}712$ & $114$ & $0$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{remark}[A stabilized non-Nielsen exchange witness]\label{rem:qstar-exchange}
On $Q^* = (\w{AbbaBBaaaaBBA},\allowbreak \w{aaBBBBBaabb})$, adjoining $z = a^2$ and cyclically rewriting the first row as $z^{-1}b^2 a b^{-2} z^2 b^{-2}$ allows solving the first relator for $a = \w{BBzbbZZbb}$ and eliminating $a$ to obtain the pair $(\w{aBBBBBabb},\allowbreak \w{ABBabbAAbbBBabbAAbb})$ after renaming $z \mapsto a$. Under the right-permutation action on $\{0,\dots,7\}$ sending $a \mapsto\allowbreak (1,0,3,4,5,6,7,2)$ and $b \mapsto\allowbreak (2,5,1,3,4,0,7,6)$ (which kills the first relator of $Q^*$), the commutators $[a,b]$ and $[a^2,b]$ have cycle-length profiles $(1,2,2,3)$ and $(4,4)$, which differ. Elementary Nielsen moves preserve the commutator up to conjugacy and inversion, so $(a^2,b)$ is not Nielsen equivalent to $(a,b)$ in that fixed one-relator quotient, while $18$ subsequent slides and ambient basis substitutions reach $(\w{BABaba}, \w{BBaaaaB})$, matching $\AK(3)$ up to letter swap, row reversal, inversion, and cyclic rotation. Because this transition uses an exchange of generators and ambient basis changes, it furnishes no $18$-move ordinary path, and we withhold any claim of completeness for iterated inverse power exchanges. For reproducibility, write $N_0,N_2,N_3,H$ for the substitutions $(ab,b),(a,ba),(a,bA),(b,a)$, respectively. For $L(i,e,h,k)$ number rows from zero, rotate row $i$ by $h$ and append the other row rotated by $k$ after first inverting that donor if $e=1$. Cyclically reduce both rows after each block. In running order we use
\[
\begin{gathered}
 N_0^2,\ L(0,1,2,10),\ L(1,0,0,9),\ L(0,1,0,6),\ L(0,1,2,1),\\
 L(1,1,1,1),\ L(0,0,0,2),\ N_3^4,\ L(1,0,0,3),\ L(1,0,0,2),\\
 N_2,\ L(1,0,0,3)^2,\ H .
\end{gathered}
\]
Powers repeat blocks, including the reductions. Lackenby's thickenability criterion~\cite[Theorems~1.2 and~1.3]{Lackenby2026} requires a geometric hypothesis not established here.
\end{remark}

\subsection{Reproducibility procedure and verification boundaries}\label{subsec:repro}

Every finite calculation entering our proofs is reproducible from scratch without external files:
\begin{enumerate}
\item \emph{Progressions and basis transport (Corollary~\ref{cor:p1-rays}, Propositions~\ref{prop:p1-aut}--\ref{prop:power-triangles}).} Implement free reduction on strings over $\w{abAB}$ via a stack, verify $f \circ f^{-1} = f^{-1} \circ f = \mathrm{id}$ and the oriented cyclic projections in $C_3 * C_2$ and $C_4 * C_3$, enumerate the four candidate values $7 < M \le 11$ (discard $M=9$ by $\gcd(2M,21)>1$) in Theorem~\ref{thm:carrying} to obtain~\eqref{eq:p1-two-rays}, verify the conjugacy and rotation identities for $D, E, L$ on $(r,s)$ and $(u,w)$, and check the $49$ ordered pairs of partial injections on a two-element set ($4$ fixed cases and $1$ swap case satisfying $(V \circ U)^6(0) = 0$ and $V(U^2(0)) = 0$).
\item \emph{Two-coset cone enumeration (Theorem~\ref{thm:support-three}).} Represent the two copies of a pair $(w_1, w_2)$ on $2(|w_1| + |w_2| - 1)$ polygon vertices with directed $\{a,b\}$-edges tagged by slot index in $\{0,1,2,3\}$. Maintain a union-find partition on vertices, folding forward and backward transitions until stationary. Enumerate unordered initial vertex joins $(v_1, v_2)$ between the two folded copies (up to copy exchange when identical), fold, inspect, and iterate over unordered distinct vertex pairs $(x,y)$ of the folded graph, folding and inspecting each quotient. Run the exact integer double-description minimal-support recursion and connected-component split of Section~\ref{sec:support} with arbitrary-precision integers to reproduce Table~\ref{tab:cone-counts}, Table~\ref{tab:control-calibration}, and the alternating-parity exclusion of all $660$ connected branches across the $42$ sheared cyclic cuts of $\AK(3)$. As an independent alternative, choose independent columns of the matrix of signed edge forms spanning its image. In dimension $d>0$, intersect every $d-1$ independent edge equalities and test both directions of the resulting line against all inequalities. This lists every extreme ray since a smaller active rank would allow perturbation in two independent directions within the face. Check connected support on every nonempty subset of the listed rays by summing them. Count each enumeration instance once, including repeated graphs, and each feasible sign once per instance.
\item \emph{Exceptional $(4,3)$ turn-interval test (Theorem~\ref{thm:one-aux}, Step~3).} Apply the same two-component join-and-fold enumerator (without copy-exchange symmetry) to the words $\w{aaabb}$ ($5$ vertices) and $(\w{aaaabbb})^6\allowbreak\w{aaaaaaaabbb}$ ($53$ vertices). Across all $390{,}087$ folded quotients, verify that at least two $x$-steps or one $y$-step of the second cycle lie outside the first cycle and intersect the rational half-lines $\bar{f}(e) \ge 0$, $D(v) \ge 0$, and $D(u) + D(v) \le \bar{f}(e)$ from~\eqref{eq:turn-ineq} via exact integer cross-products to confirm zero feasible intervals.
\end{enumerate}

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}